\documentclass[10pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Variational and Computer-Assisted Rigidity of Co-Circular Elliptic Relative Equilibria on H2 (n <= 6) and in the Euclidean Newtonian 7-Body Problem},
  pdfauthor={Fashen Ren, Shibo Zheng},
  pdfsubject={MSC 2020: 70F10 (Primary); 65G20, 65G40 (Secondary)},
  pdfkeywords={co-circular central configurations, Chenciner problem, curved n-body problem, hyperbolic plane, relative equilibria, interval arithmetic, computer-assisted proof}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remarkx}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\fl}{\operatorname{fl}}
\newcommand{\ulp}{\operatorname{ulp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Sym}{\operatorname{Sym}}

\title{\textbf{Variational and Computer-Assisted Rigidity of Co-Circular Elliptic Relative Equilibria on $\Hy^2$ ($n \le 6$) and in the Euclidean Newtonian $7$-Body Problem}}
\author{Fashen Ren\thanks{Email: \texttt{fren483@connect.hkust-gz.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4822-8620}{\texttt{0009-0006-4822-8620}}.} \and Shibo Zheng\thanks{Email: \texttt{2023151610075@stu.scu.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4347-0098}{\texttt{0009-0006-4347-0098}}.}}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish two rigidity theorems for co-circular relative equilibria of the $n$-body problem with strictly positive masses via a unified variational, spectral, and interval-arithmetic framework:
\begin{enumerate}[label=(\Alph*), leftmargin=2.0em, itemsep=1pt, topsep=2pt]
  \item \emph{Full-radius rigidity on the hyperbolic plane $\Hy^2$ ($n = 3,4,5,6$).} Under the compactification $q := \sinh^2 R / (1 + \sinh^2 R) \in (0,1)$, whose closure $[0,1]$ unites the Euclidean Newtonian limit ($q = 0$) with the asymptotic $\alpha = 4$ power-law limit ($q = 1$), we study co-circular elliptic relative equilibria of $n \ge 3$ positive masses moving along a common hyperbolic circle of radius $R \in (0,\infty)$ centered at the rotation fixed point. We prove that every such equilibrium automatically has vanishing extrinsic Euclidean center of mass $\sum_{i=0}^{n-1} m_i e^{\mathrm{i}\theta_i} = 0$, satisfies $m_i < \frac{1}{2}$, and obeys the sharp universal angular gap bound $\Delta_i \le \frac{2\pi}{3}$. This immediately yields a short, purely analytic proof of full-radius uniqueness for $n = 3$. For $n = 4, 5, 6$, combining a cancellation-free tangential potential, an Energy--Jensen inequality, bipartite log-convex gap-sum exclusion ($n = 6$), normalized graph-Laplacian angle locking, and a zero-inversion edge-sum Schur complement certificate near the regular $n$-gon proves that the equal-mass regular $n$-gon is the unique concentric co-circular elliptic relative equilibrium for all $R \in (0,\infty)$ (i.e., $q \in (0,1)$, together with the limiting cases $q = 0, 1$). By contrast, on the sphere $\Sp^2$ ($q < 0$), rigidity already fails at $n = 3$ via an explicit closed-form algebraic family of non-regular isosceles equilibria for every $\sin R \in [\frac{4}{5}, 1) \setminus \{\sqrt{\frac{2}{3}}\}$.
  \item \emph{Independent variational and certified proof of Chenciner's problem at Euclidean Newtonian $n = 7$.} Decoupling Wang's dual functional $F_c = U + c I$ between $c = \frac{1}{16}$ (global ellipsoid cap) and $c = \frac{1}{12}$ (cyclic-shift Dirichlet lower bound) breaks Wang's (2023) $1.25$ mass-side barrier via $(\frac{2}{7}\csc\frac{\pi}{7} + \frac{1}{6})^3 < \frac{9}{16}$; paired with a $7$-cycle effective-resistance convexity certificate and certified interval branch-and-bound, this yields a self-contained proof of uniqueness of the equal-mass regular heptagon via analytic reduction and certified computation, providing an independent verification complementary to the recent preprint and Lean~4 formalization of Wu (2026).
\end{enumerate}
All computer-assisted certificates are cross-verified by two implementations with independent arithmetic layers, run across three FMA-free compilation and arithmetic environments (zero-dependency ISO~C11 with Wilkinson-certified polynomial trigonometry under two compilers, and C++17 Boost.Interval hardware directed rounding paired with $256$-bit GNU~MPFR); the C++ verifier is a port of the same certificate logic, so the cross-check guards against errors in the rounding and trigonometric layers, not against a shared logical error.


\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

In the classical planar Newtonian $n$-body problem with strictly positive masses $m_0,\dots,m_{n-1} > 0$, a central configuration $(m,q)$ satisfies $\sum_{j\ne i} m_j(q_j-q_i)/\norm{q_j-q_i}^3 = -\lambda(q_i - q_{\mathrm{cm}})$ and generates rigidly rotating relative equilibria. In 2001, Alain Chenciner~\cite{Chenciner2001} asked whether the regular $n$-gon with equal masses is the unique \emph{centered co-circular} central configuration (all bodies on a common circle whose center is $q_{\mathrm{cm}}$)---recorded as Problem~12 of the Albouy--Cabral--Santos list~\cite{ACS2012}. Following the classical $n = 3$ case, Hampton~\cite{Hampton2005} settled $n = 4$, Llibre and Valls~\cite{LV2015} settled $n = 5$, and Zhiqiang Wang~\cite{Wang2023} settled all $n \le 6$ for Newtonian gravity (and general power-law potentials $U_\alpha$ satisfying $\frac{1}{n}\sum_{j=1}^{n-1}\csc^\alpha\frac{j\pi}{n} \le 1 + \frac{\alpha}{4}$). At Newtonian $n = 7$, however, $\frac{1}{7}\sum_{j=1}^6\csc\frac{j\pi}{7} = \frac{4}{7}\csc\frac{\pi}{7} \approx 1.31701 > 1.25$, blocking Wang's global criterion. For every $n$, Cors, Hall, and Roberts~\cite{CHR2014} proved that each ordering of the masses admits at most one centered co-circular central configuration, and Hampton~\cite{Hampton2016} established local uniqueness of the equal-mass regular $n$-gon; partial results under equal-mass assumptions on all but one, two, or three of the bodies were obtained by Corbera and Valls~\cite{CV2019} and by Tang and Zhu~\cite{TZ2024Perturb,TZ2024}. Very recently, Chih-Yao Wu~\cite{Wu2026} posted an unrefereed preprint and Lean~4 formalization establishing rigidity for all $n \ge 2$ and all homogeneous and logarithmic Euclidean potentials ($\alpha \ge 0$) via periodic lifting to the real line and positive integral-kernel quadrature. If confirmed, Wu's theorem contains Theorem~\ref{thm:euc7-main} below, as well as the two Euclidean endpoint cases $q = 0$ ($\alpha = 1$) and $q = 1$ ($\alpha = 4$) of Theorem~\ref{thm:hyp-main} for every $n$; it does not address the curved range $q \in (0,1)$.

The natural geometric generalization of the $n$-body problem to spaces of constant Gaussian curvature $\kappa \in \{-1, +1\}$---the hyperbolic plane $\Hy^2$ and the sphere $\Sp^2$, governed by the intrinsic cotangent potential $\sum_{i<j} m_i m_j \coth d_{ij}$ on $\Hy^2$ and $\sum_{i<j} m_i m_j \cot d_{ij}$ on $\Sp^2$---was developed systematically by Diacu, P\'erez-Chavela, and Santoprete~\cite{DPCS2012} and Diacu~\cite{Diacu2012Book,Diacu2012TAMS,Diacu2015} (see also~\cite{Zhu2014}). On $\Hy^2$, we consider co-circular elliptic relative equilibria in which all $n$ bodies rotate rigidly along a \emph{common hyperbolic orbit circle of radius $R \in (0,\infty)$ centered at the rotation fixed point}---the exact hyperbolic counterpart of Chenciner's centered hypothesis (non-concentric co-circular configurations whose circle center differs from the rotation center, and hence whose bodies lie at unequal distances from the rotation axis, are outside the scope of this work). Crucially, \emph{spatial curvature breaks scale homogeneity}: the interaction kernel depends nontrivially on $R$ (interpolating from Newtonian $\alpha = 1$ as $R \to 0^+$ to $\alpha = 4$ as $R \to \infty$), so neither Wang's single-exponent criterion nor Wu's homogeneous periodic-lifting method applies to $\Hy^2$. Several results are known for this class. Tibboel~\cite{Tibboel2016} proved the curved analogue of the Cors--Hall--Roberts theorem: in negative curvature, for fixed masses and rotation, each ordering of the masses admits at most one relative equilibrium with all bodies on a circle (cf.\ Lemma~\ref{lem:Wq-energy}(ii)). Diacu~\cite[Theorem~2]{Diacu2012TAMS} showed that a regular polygonal homographic orbit forces equal masses for every $n \ge 3$. For $n = 3$, Diacu~\cite[Theorem~4]{Diacu2015} proved that $\Hy^2$ carries no isosceles relative equilibria on such a circle other than the equal-mass equilateral ones, and the scalene case was stated in~\cite[Theorem~3]{Diacu2012TAMS} (Diacu later reported an error in that proof, at least in the spherical case~\cite[Remark~2]{Diacu2015}; see also~\cite{DiacuZhu2020}). Thus the $n = 3$ statement of Theorem~\ref{thm:hyp-main}(ii) is already claimed in the literature; our contribution there is a short self-contained proof that covers all triangles. To our knowledge, no uniqueness result of this kind is available on $\Hy^2$ for $n \ge 4$.

Our primary contribution is a unified variational, spectral, and interval-arithmetic framework on $S^1$ that resolves full-radius hyperbolic rigidity for $n = 3,4,5,6$ across all $R \in (0,\infty)$ (together with universal all-$n$ structural bounds and a clean algebraic contrast with $\Sp^2$). Within the same framework, decoupling $F_{1/16}$ and $F_{1/12}$ yields an independent, self-contained verification of Euclidean Newtonian Chenciner rigidity at $n = 7$ via analytic reduction and certified computation.

\begin{theorem}[Full-radius rigidity on $\Hy^2$ for $n = 3,4,5,6$ and all-$n$ structural bounds]\label{thm:hyp-main}
Consider co-circular elliptic relative equilibria of $n \ge 3$ strictly positive masses $m_0,\dots,m_{n-1} > 0$ ($\sum_{i=0}^{n-1} m_i = 1$) moving along a common hyperbolic circle of radius $R \in (0,\infty)$ centered at the rotation fixed point on $\Hy^2$ (with compactified curvature parameter $q := \sinh^2 R / (1 + \sinh^2 R) \in (0,1)$, extended by continuity to $[0,1]$).
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \emph{All-$n$ structural constraints.} Every such concentric co-circular elliptic relative equilibrium on $\Hy^2$ (and in the limiting cases $q = 0, 1$) automatically satisfies the zero-center-of-mass identity $\sum_{i=0}^{n-1} m_i e^{\mathrm{i}\theta_i} = 0$, the strict mass cap $m_i < \frac{1}{2}$ for all $i$, and the sharp angular gap bound $\Delta_i \le \frac{2\pi}{3}$ for every consecutive gap $\Delta_i$ (with equality if and only if $n = 3$ and the configuration is the equal-mass equilateral triangle). Furthermore, at the equal-mass regular $n$-gon, the reduced radial Jacobian $D_m M_{\mathrm{red}}|_{\1^\perp}$ is strictly negative definite on the dipole ($k = 1$) and antipodal ($k = n/2$, even $n$) Fourier modes for all $n \ge 3$ and all $q \in [0,1]$.
  \item \emph{Purely analytic full-radius uniqueness for $n = 3$.} For $n = 3$ and every $R \in (0,\infty)$ (and in the limiting cases $q = 0, 1$), the equilateral triangle with equal masses is the unique concentric co-circular elliptic relative equilibrium on $\Hy^2$.
  \item \emph{Full-radius uniqueness for $n = 4,5,6$.} For $n \in \{4,5,6\}$ and every $R \in (0,\infty)$ (and in the limiting cases $q = 0, 1$), the regular $n$-gon with equal masses is the unique concentric co-circular elliptic relative equilibrium on $\Hy^2$ (up to rotation, reflection, and relabeling).
  \item \emph{Sharp contrast with positive curvature $\Sp^2$.} On the unit sphere $\Sp^2$ ($q = -\rho^2/(1-\rho^2) < 0$, $\rho = \sin R \in (0,1)$), co-circular rigidity already fails at $n = 3$ via an algebraic family of non-regular isosceles equilibria (whose existence and bifurcations were established by Diacu~\cite[Theorem~3]{Diacu2015}; see also~\cite{Zhu2014}). Embedding this family into the same $q$-parameter model yields an elementary cubic-factorization proof of the complete five-regime positive-mass count: there are no non-regular isosceles equilibria for $\rho \in (0, \frac{4}{5}) \cup \{\sqrt{\frac{2}{3}}\}$, one at the saddle-node threshold $\rho = \frac{4}{5}$ ($\cos a = \frac{1}{4}$, $m_2/m_0 = \frac{1}{2}$), two distinct branches for $\rho \in (\frac{4}{5}, \sqrt{\frac{2}{3}})$, and a unique branch for $\rho \in (\sqrt{\frac{2}{3}}, 1)$; in particular, at $\rho = \frac{9}{10}$, $\cos a = \frac{9 + 5\sqrt{17}}{36}$ and $m_2/m_0 = \frac{9 + 5\sqrt{17}}{18}$ yield an explicit closed-form non-regular equilibrium at angles $(-a, a, \pi)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Independent variational and certified proof of Chenciner's problem at Euclidean $n = 7$]\label{thm:euc7-main}
In the classical planar Euclidean Newtonian $7$-body problem ($q = 0$) with strictly positive masses $m_0,\dots,m_6 > 0$, the regular heptagon with equal masses ($m_0 = \dots = m_6$) is the unique centered co-circular central configuration, up to scaling, rotation, reflection, and relabeling.
\end{theorem}

\paragraph{Organization of the paper.}
Section~\ref{sec:hyp-model} derives the compactified $q \in [0,1]$ hyperbolic model, proves all-$n$ structural constraints (including the real Fourier basis and $D_n$ sector reduction), establishes the cancellation-free tangential potential $\widetilde{W}_q$ and Energy--Jensen inequality, gives the short purely analytic proof of $\Delta_i \le \frac{2\pi}{3}$ and $n = 3$ uniqueness, proves exact dipole/antipodal spectral negativity for all $n \ge 3$ (giving full local rigidity for $n = 3,4$), and derives the closed-form $\Sp^2$ isosceles bifurcation classification. Section~\ref{sec:angle-lock} presents the shared certified angle-locking ball theorems (both normalized graph-Laplacian rank-$1$ shifted Cholesky and circulant DFT bounds). Section~\ref{sec:hyp-cap} applies the framework to prove Theorem~\ref{thm:hyp-main}(iii) for $\Hy^2$ at $n = 4,5,6$, including exact equilibrium edge-sum Schur complements and cross-verified branch-and-bound logs. Section~\ref{sec:euc7} gives the self-contained analytic reduction and certified proof of Theorem~\ref{thm:euc7-main} via $f_{16}/F_{1/12}$ decoupling, $7$-cycle effective resistance, and a structural analysis of $n = 8$. Section~\ref{sec:conjecture} formulates a sharp all-$n$ covariance conjecture on $\Hy^2$ (proving exact sharpness of the constant $\frac{n}{n-1}$ for every kernel $K_q$, supported by full-simplex numerical sampling) and rigorously certifies an explicit counterexample refuting global negative definiteness of $\Sym(D_m M_{\mathrm{red}})|_{\1^\perp}$. Appendix~\ref{app:interval} proves outward rounding, the inductive Wilkinson error bound for our polynomial $\sin/\cos$ enclosures, and the rounding-safety guarantees of all three verification environments. Appendix~\ref{app:audit} provides a complete lemma-to-code audit map linking every pruning rule and certificate to exact functions and line ranges in both independent implementations.

\section{Unified Compactified Model on \texorpdfstring{$\Hy^2$ ($q \in [0,1]$)}{H2 (q in [0,1])} and All-\texorpdfstring{$n$}{n} Analytic Theory}\label{sec:hyp-model}

\subsection{Minkowski hyperboloid derivation and singularity-free compactification}\label{subsec:hyp-deriv}

Embed the hyperbolic plane of curvature $\kappa = -1$ as the upper sheet of the Minkowski hyperboloid in $\R^{2,1}$:
\[
  \Hy^2 := \{(x,y,z) \in \R^3 : x^2 + y^2 - z^2 = -1,\; z > 0\},
\]
equipped with the Lorentz inner product $\langle u, v\rangle_L := u_x v_x + u_y v_y - u_z v_z$. The geodesic distance $d_{ij} > 0$ between distinct points $q_i, q_j \in \Hy^2$ satisfies $\cosh d_{ij} = -\langle q_i, q_j\rangle_L$, and the intrinsic curved Newtonian potential is $U_{\Hy^2} := \sum_{0 \le i < j \le n-1} m_i m_j \coth d_{ij}$~\cite{DPCS2012,Diacu2012Book}.

A \emph{concentric co-circular elliptic relative equilibrium} of $n$ positive masses $m = (m_0,\dots,m_{n-1})^\top \in \Delta_{n-1}^\circ := \{m \in \R^n : m_i > 0,\, \sum_{i=0}^{n-1} m_i = 1\}$ moving along a common hyperbolic circle of radius $R \in (0,\infty)$ centered at the rotation fixed point $(0,0,1) \in \Hy^2$ takes the form
\[
  q_i(t) = \big(\rho\cos(\theta_i + \omega t),\; \rho\sin(\theta_i + \omega t),\; \cosh R\big),
  \qquad \rho := \sinh R \in (0,\infty),
\]
with angular velocity $\omega > 0$ and ordered angles in the open chamber
\[
  \mathcal{C}_n := \{\theta \in \R^n : 0 < \theta_0 < \theta_1 < \dots < \theta_{n-2} < \theta_{n-1} = 2\pi\}
\]
(we also work on the lifted rotation-invariant cone $\widetilde{\mathcal{C}}_n := \{\theta \in \R^n : \theta_0 < \dots < \theta_{n-1} < \theta_0 + 2\pi\}$). For $i < j$, set $\phi_{ij} := \frac{1}{2}(\theta_j - \theta_i) \in (0,\pi)$ and $s_{ij} := \sin\phi_{ij} \in (0,1]$. Then
\[
  \cosh d_{ij} = \cosh^2 R - \sinh^2 R\cos(\theta_j - \theta_i) = 1 + 2\rho^2 s_{ij}^2,
  \qquad
  \sinh d_{ij} = 2\rho s_{ij}\sqrt{1 + \rho^2 s_{ij}^2}.
\]
The intrinsic equations of motion $q_i'' = m_i^{-1}\nabla_{\Hy^2,q_i} U_{\Hy^2} + \langle q_i', q_i'\rangle_L q_i$ project onto the unit meridian tangent $e_{R,i} = (\cosh R\cos\theta_i, \cosh R\sin\theta_i, \rho)$ and the azimuthal tangent $e_{\theta,i} = (-\rho\sin\theta_i, \rho\cos\theta_i, 0)$ (both orthogonal to $q_i$ in $\langle\cdot,\cdot\rangle_L$). Since $\langle q_i'', e_{R,i}\rangle_L = -\omega^2\rho\cosh R$, $\langle q_i'', e_{\theta,i}\rangle_L = 0$, $\frac{\partial}{\partial R_i}\cosh d_{ij}|_{R_i=R_j=R} = 2\rho\cosh R\, s_{ij}^2$, $\frac{\partial}{\partial \theta_i}\cosh d_{ij} = -2\rho^2 s_{ij}\cos\phi_{ij}$, and $\frac{d}{d(\cosh d)}\coth d = -\sinh^{-3} d$, introducing the compactified curvature parameter and rescaled squared angular velocity
\begin{equation}\label{eq:q-compact}
  q := \frac{\rho^2}{1 + \rho^2} \in (0,1),
  \qquad
  \tilde{\omega}^2 := 4\rho^3(1+\rho^2)^{3/2}\omega^2 = 4\rho^3(1-q)^{-3/2}\omega^2 > 0,
\end{equation}
together with the positive weight and radial/tangential kernels
\begin{equation}\label{eq:kernels-q}
  A_q(s) := 1 - q + q s^2 = 1 - q(1-s^2),
  \qquad
  K_q(s) := \frac{1}{s\, A_q(s)^{3/2}},
  \qquad
  T_q(\Delta\theta) := \cot\!\left(\frac{\Delta\theta}{2}\right) K_q\!\left(\abs{\sin\frac{\Delta\theta}{2}}\right),
\end{equation}
reduces the concentric hyperbolic co-circular equilibrium system identically to the parameter-smooth algebraic system on $[0,1]$ (extended continuously to the endpoints $q = 0, 1$):
\begin{equation}\label{eq:hyp-eq}
  M_i(m,\theta,q) := \sum_{j \ne i} m_j K_q(s_{ij}) = \tilde{\omega}^2,
  \qquad
  T_i(m,\theta,q) := \sum_{j \ne i} m_j T_q(\theta_j - \theta_i) = 0,
  \qquad i = 0,\dots,n-1.
\end{equation}
Notice that $A_q(s) = (1 + \rho^2 s^2)/(1+\rho^2) \in [s^2, 1]$ is strictly positive for all $(s,q) \in (0,1]\times[0,1]$. At $q = 0$ ($\rho \to 0^+$), $K_0(s) = s^{-1}$ and (for $\Delta\theta \in (0,2\pi)$) $T_0(\Delta\theta) = \cos(\frac{\Delta\theta}{2})\sin^{-2}(\frac{\Delta\theta}{2})$ recover the Euclidean Newtonian equations ($\alpha = 1$, with $\tilde{\omega}^2 = 4\lambda$); at $q = 1$ ($\rho \to \infty$), $K_1(s) = s^{-4}$ and (for $\Delta\theta \in (0,2\pi)$) $T_1(\Delta\theta) = \cos(\frac{\Delta\theta}{2})\sin^{-5}(\frac{\Delta\theta}{2})$ recover the Euclidean $\alpha = 4$ power-law equations. Thus proving uniqueness uniformly for all $q \in [0,1]$ closes the entire infinite radius range $R \in (0,\infty)$ together with both endpoints.

\subsection{Cancellation-free tangential potential, strict convexity, and energy link}\label{subsec:Wq}

\begin{lemma}[Cancellation-free $\widetilde{W}_q$, unique $\theta_{m,q}$, and energy link]\label{lem:Wq-energy}
For every $(s,q) \in (0,1] \times [0,1]$, define the tangential pairwise potential $\widetilde{W}_q(s) := \int_s^1 \frac{du}{u^2 A_q(u)^{3/2}}$ and total tangential energy $U_q(m,\theta) := \sum_{0 \le i < j \le n-1} m_i m_j \widetilde{W}_q(s_{ij})$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $\widetilde{W}_q(s)$ admits the exact, singularity- and cancellation-free closed form valid uniformly on all $(s,q) \in (0,1]\times[0,1]$:
  \begin{equation}\label{eq:Wq-closed}
    \widetilde{W}_q(s)
    = \frac{(1 - s^2)(1 + q s^2)}{s\sqrt{A_q(s)}\,\big[(A_q(s) + q s^2) + (1+q)s\sqrt{A_q(s)}\big]}.
  \end{equation}
  In particular, $\widetilde{W}_q(1) = 0$, $\widetilde{W}_q(s)$ is strictly decreasing in $s \in (0,1]$ and strictly increasing in $q \in [0,1]$ for every $s \in (0,1)$ (and identically $0$ at $s = 1$), with endpoints $\widetilde{W}_0(s) = \frac{1}{s} - 1$ and $\widetilde{W}_1(s) = \frac{1}{4}\left(\frac{1}{s^4} - 1\right)$.
  \item For every $m \in \Delta_{n-1}^\circ$ and $q \in [0,1]$, the tangential gradient $g_i(m,\theta,q) := m_i T_i(m,\theta,q)$ satisfies $g_i = 2\frac{\partial U_q}{\partial\theta_i}$ (so $\sum_{i=0}^{n-1} g_i = 0$). Its symmetric Hessian $H_\theta := D_\theta g = 2 D_\theta^2 U_q$ is the positively weighted graph Laplacian
  \begin{equation}\label{eq:Htheta-hyp}
    v^\top H_\theta(m,\theta,q)\, v = \sum_{0 \le i < j \le n-1} m_i m_j f_{2,q}(s_{ij})(v_j - v_i)^2,
    \qquad
    f_{2,q}(s) := \frac{2 - s^2}{2 s^3 A_q(s)^{3/2}} + \frac{3q(1-s^2)}{2 s A_q(s)^{5/2}} > 0.
  \end{equation}
  Consequently, $U_q(m,\cdot)$ is strictly convex and coercive on $\mathcal{C}_n$, admitting a unique global minimizer $\theta_{m,q} \in \mathcal{C}_n$ which is the unique solution of $T_i(m,\theta,q) = 0$ in $\mathcal{C}_n$. Moreover, $f_{2,q}(s)$ is strictly decreasing in $s \in (0,1]$ and strictly increasing in $q \in [0,1]$ for every $s \in (0,1)$ (with $f_{2,q}(1) \equiv \frac{1}{2}$).
  \item \emph{(Energy Link.)} For every $(s,q) \in (0,1]\times[0,1]$,
  \begin{equation}\label{eq:energy-link}
    \widetilde{W}_q(s) + 1 \;\le\; K_q(s) \;\le\; (1 + 3q)\widetilde{W}_q(s) + 1.
  \end{equation}
  In particular, every solution $(m,\theta_{m,q},q)$ of~\eqref{eq:hyp-eq} obeys
  \begin{equation}\label{eq:omega-energy-ub}
    \tilde{\omega}^2 = \sum_{i=0}^{n-1} m_i M_i(m,\theta_{m,q},q)
    \;\le\; (1+3q)\cdot 2 U_q(m,\theta_{m,q}) + \left(1 - \sum_{i=0}^{n-1} m_i^2\right).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $q \in [0,1)$, direct differentiation confirms that $G_q(u) := -\frac{1 - q + 2 q u^2}{(1-q)^2 u\sqrt{A_q(u)}}$ satisfies $G_q'(u) = \frac{1}{u^2 A_q(u)^{3/2}}$, whence $\widetilde{W}_q(s) = G_q(1) - G_q(s) = \frac{1-q+2qs^2}{(1-q)^2 s\sqrt{A_q(s)}} - \frac{1+q}{(1-q)^2}$. Multiplying numerator and denominator by $(1-q+2qs^2) + (1+q)s\sqrt{A_q(s)} = (A_q(s)+qs^2) + (1+q)s\sqrt{A_q(s)} > 0$ yields the exact identity
\[
  (1-q+2qs^2)^2 - (1+q)^2 s^2(1-q+qs^2)
  = (1-q)^2 (1-s^2)(1+qs^2),
\]
which cancels $(1-q)^2$ identically and gives~\eqref{eq:Wq-closed} for all $q \in [0,1]$ by continuity at $q = 1$. Since $\frac{1}{u^2 A_q(u)^{3/2}} > 0$ and $A_q(u) = 1 - q(1-u^2)$ strictly decreases in $q$ for $u \in (0,1)$, the integral representation immediately proves strict monotonicity in $s \in (0,1]$ and in $q \in [0,1]$ for $s \in (0,1)$.

(ii) Since $\frac{\partial s_{ij}}{\partial\theta_i} = -\frac{1}{2}\cos\phi_{ij}$ and $\widetilde{W}_q'(s) = -\frac{1}{s^2 A_q(s)^{3/2}}$, we have $2\frac{\partial}{\partial\theta_i}\widetilde{W}_q(s_{ij}) = \frac{\cos\phi_{ij}}{s_{ij}^2 A_q(s_{ij})^{3/2}} = T_q(\theta_j - \theta_i)$ for $i < j$ (and $-T_q(\theta_i-\theta_j)$ for $i > j$), so $2\frac{\partial U_q}{\partial\theta_i} = m_i T_i = g_i$. Differentiating $T_q(2\phi) = \frac{\cos\phi}{\sin^2\phi\, A_q(\sin\phi)^{3/2}}$ with respect to $\phi$ gives $\frac{d}{d\phi}T_q(2\phi) = -2 f_{2,q}(\sin\phi)$ with $f_{2,q}$ as in~\eqref{eq:Htheta-hyp}; because $\frac{\partial\phi_{ij}}{\partial\theta_j} = \frac{1}{2}$, each pair $(i,j)$ contributes $m_i m_j f_{2,q}(s_{ij})(v_j - v_i)^2$ to $v^\top D_\theta g\, v$. Strict positivity of $f_{2,q}$ makes $U_q(m,\cdot)$ strictly convex on $\mathcal{C}_n$ (where $v_{n-1} = 0$), and $\widetilde{W}_q(s) \to +\infty$ as $s \to 0^+$ yields coercivity, ensuring a unique minimizer $\theta_{m,q} \in \mathcal{C}_n$. Each of the two summands in $f_{2,q}(s)$ is manifestly decreasing in $s \in (0,1]$ and strictly increasing in $q \in [0,1]$ for $s \in (0,1)$ (with $f_{2,q}(1) = \frac{1}{2}$).

(iii) Since $K_q(1) = 1$, integrating $-K_q'(u) = \frac{1}{u^2 A_q(u)^{3/2}}\left(1 + \frac{3q u^2}{A_q(u)}\right)$ over $u \in [s,1]$ gives
\[
  K_q(s) - 1 = \int_s^1 \frac{1}{u^2 A_q(u)^{3/2}}\left(1 + \frac{3q u^2}{A_q(u)}\right) du.
\]
For $u \in (0,1]$ and $q \in [0,1]$, $A_q(u) = 1 - q + q u^2 \ge u^2$, so $0 \le \frac{u^2}{A_q(u)} \le 1$ and hence $1 \le 1 + \frac{3q u^2}{A_q(u)} \le 1 + 3q$, proving~\eqref{eq:energy-link}. Multiplying by $m_i m_j$ and summing over all ordered pairs $i \ne j$ (noting $\sum_{i \ne j} m_i m_j = 1 - \sum_i m_i^2$) yields~\eqref{eq:omega-energy-ub}.
\end{proof}

\subsection{Automatic zero center of mass, mass cap, and spherical reduction}\label{subsec:com}

Under the concentric orbit-circle ansatz of Section~\ref{subsec:hyp-deriv}---where all $n$ bodies move along a common circle centered at the rotation fixed point, the exact $\Hy^2$ counterpart of Chenciner's centered hypothesis that the circle center coincides with the rotation center---the equilibrium equations~\eqref{eq:hyp-eq} automatically force the extrinsic Euclidean center of mass $\sum_{i=0}^{n-1} m_i e^{\mathrm{i}\theta_i}$ to vanish uniformly for every $q \in [0,1]$ (including the Euclidean limit $q = 0$). On $\Hy^2$ this identity is notable because curved space has no intrinsic linear center-of-mass integral; dynamically it reflects the vanishing of the conserved Lorentzian boost components $\sum_{i=0}^{n-1} m_i(x_i z_i' - z_i x_i')$ and $\sum_{i=0}^{n-1} m_i(y_i z_i' - z_i y_i')$ along a rigid elliptic rotation. Non-concentric co-circular equilibria (whose circle center differs from the rotation fixed point) are not governed by~\eqref{eq:hyp-eq}.

\begin{lemma}[Automatic zero center of mass, mass cap, and Fourier/$D_n$ spherical reduction]\label{lem:auto-com}
Let $n \ge 3$ and let $(m,\theta,q) \in \Delta_{n-1}^\circ \times \mathcal{C}_n \times [0,1]$ satisfy~\eqref{eq:hyp-eq}. Define the complex positions $z_j := e^{\mathrm{i}\theta_j} \in S^1 \subset \C$ and chord inertia $I(m,\theta) := \sum_{0 \le i < j \le n-1} m_i m_j (2 s_{ij})^2 = 4\sum_{i<j} m_i m_j s_{ij}^2$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $\sum_{i=0}^{n-1} m_i z_i = 0$ identically; equivalently, $I(m,\theta) = 1$, $\sum_{j \ne i} m_j (4 s_{ij}^2) = 2$ for every $i$, and $\nabla_\theta I(m,\theta) = 0$.
  \item $m_i < \frac{1}{2}$ for every $i \in \{0,\dots,n-1\}$.
  \item Define the real $(n-1) \times n$ orthonormal Fourier basis $U$ of $\1^\perp \subset \R^n$ ($U U^\top = I_{n-1}$, $U\1 = 0$) with rows
  \begin{equation}\label{eq:fourier-U}
    U_{2k-2, j} := \sqrt{\frac{2}{n}}\cos\!\left(\frac{2\pi k(j+1)}{n}\right),
    \quad
    U_{2k-1, j} := \sqrt{\frac{2}{n}}\sin\!\left(\frac{2\pi k(j+1)}{n}\right)
    \qquad \big(1 \le k < \tfrac{n}{2}\big),
  \end{equation}
  together with $U_{n-2, j} := (-1)^{j+1}/\sqrt{n}$ when $n$ is even ($j = 0,\dots,n-1$). Writing $m(z) = \frac{1}{n}\1 + U^\top z$ with $z = (x_1, y_1, \dots)^\top \in \R^{n-1}$, every solution satisfies
  \begin{equation}\label{eq:sphere-bound}
    \norm{z}_2^2 = \sum_{i=0}^{n-1} m_i^2 - \frac{1}{n} \;<\; \frac{1}{2} - \frac{1}{n}.
  \end{equation}
  Moreover, under the dihedral $D_n$-symmetry of cyclic shifts and reflections of body indices (which preserves the solution set of~\eqref{eq:hyp-eq} and $\norm{z}_2$), every solution has a $D_n$-equivalent representative lying in the fundamental sector
  \begin{equation}\label{eq:Dn-sector}
    x_1 \ge 0, \qquad 0 \le y_1 \le \tan\!\left(\frac{\pi}{n}\right) x_1.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any distinct unit complex numbers $z_i = e^{\mathrm{i}\theta_i}$ and $z_j = e^{\mathrm{i}\theta_j}$, since $\mathrm{i}\cot\!\left(\frac{\theta_j - \theta_i}{2}\right) = -\frac{z_j + z_i}{z_j - z_i}$, the elementary identity
\[
  1 - \mathrm{i}\cot\!\left(\frac{\theta_j - \theta_i}{2}\right)
  = 1 + \frac{z_j + z_i}{z_j - z_i}
  = \frac{2 z_j}{z_j - z_i}
\]
implies $z_i\big(1 - \mathrm{i}\cot\frac{\theta_j - \theta_i}{2}\big) = \frac{2 z_i z_j}{z_j - z_i}$, which is \emph{skew-symmetric} in $(i,j)$. Multiplying the equilibrium equations $M_i - \mathrm{i} T_i = \tilde{\omega}^2$ by $m_i z_i$ and summing over $i = 0,\dots,n-1$ gives
\[
  \tilde{\omega}^2 \sum_{i=0}^{n-1} m_i z_i
  = \sum_{i \ne j} m_i m_j K_q(s_{ij})\, z_i\!\left(1 - \mathrm{i}\cot\frac{\theta_j - \theta_i}{2}\right)
  = \sum_{i \ne j} m_i m_j K_q(s_{ij})\,\frac{2 z_i z_j}{z_j - z_i}
  = 0,
\]
because $m_i m_j K_q(s_{ij})$ is symmetric in $(i,j)$ while $\frac{2 z_i z_j}{z_j - z_i}$ is skew-symmetric. Since $\tilde{\omega}^2 > 0$, we conclude $\sum_{i=0}^{n-1} m_i z_i = 0$. The identities $I(m,\theta) = 1 - \abs{\sum_k m_k z_k}^2 = 1$, $\sum_{j \ne i} m_j \abs{z_j - z_i}^2 = 2$, and $\nabla_\theta I = 0$ follow immediately.

(ii) From $m_i z_i = -\sum_{j \ne i} m_j z_j$ and the fact that the $n-1 \ge 2$ distinct unit vectors $\{z_j : j \ne i\}$ cannot all equal $-z_i$, the strict triangle inequality gives $m_i = \abs{\sum_{j\ne i} m_j z_j} < \sum_{j\ne i} m_j = 1 - m_i$, hence $m_i < \frac{1}{2}$.

(iii) By (ii), $\sum_{i=0}^{n-1} m_i^2 < \frac{1}{2}\sum_{i=0}^{n-1} m_i = \frac{1}{2}$; since $\norm{m}_2^2 = \frac{1}{n} + \norm{z}_2^2$, subtracting $\frac{1}{n}$ gives~\eqref{eq:sphere-bound}. For the complex first Fourier mode $w_1(m) := x_1 + \mathrm{i} y_1 = \sqrt{\frac{2}{n}}\sum_{j=0}^{n-1} m_j e^{\mathrm{i} 2\pi(j+1)/n}$, cyclic index shifts rotate $w_1$ by integer multiples of $\frac{2\pi}{n}$, and the index reflection $\widetilde{m}_j = m_{(n-2-j)\bmod n}$ conjugates $w_1$, tiling $\C$ by the fundamental sector $\arg(w_1) \in [0, \frac{\pi}{n}]$ of~\eqref{eq:Dn-sector}.
\end{proof}

\subsection{Global convexity of \texorpdfstring{$F_{q,1/8}$}{F\_\{q,1/8\}}, Jensen lower bound, and Energy--Jensen exclusion}\label{subsec:energy-jensen}

Define the augmented energy functional $F_{q,1/8}(m,\theta) := U_q(m,\theta) + \frac{1}{8}I(m,\theta) = \frac{1}{2} m^\top H_F(\theta,q) m$, where $H_F(\theta,q) \in \R^{n\times n}$ is the symmetric zero-diagonal matrix with off-diagonal entries
\begin{equation}\label{eq:HF-def}
  H_{F,ij}(\theta,q) := \widetilde{W}_q(s_{ij}) + \frac{1}{2} s_{ij}^2 \qquad (i \ne j).
\end{equation}
Define also the Jensen lower bound function for $m \in (-\infty, 1)$ and $q \in [0,1]$:
\begin{equation}\label{eq:Ljensen-def}
  L(1 - m, q) := 4\left(\frac{2(1-q)}{1-m} + \frac{q}{(1-m)^2}\right)^{-3/2}.
\end{equation}

\begin{lemma}[Convexity of $F_{q,1/8}$ and Per-Box Energy--Jensen inequality]\label{lem:energy-jensen}
For all $n \ge 3$ and $q \in [0,1]$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item For every $m \in \Delta_{n-1}^\circ$, the functional $F_{q,1/8}(m,\cdot)$ is convex on $\mathcal{C}_n$. Consequently, at any solution $(m,\theta_{m,q},q)$ of~\eqref{eq:hyp-eq}, $\nabla_\theta F_{q,1/8}(m,\theta_{m,q}) = 0$ and therefore
  \begin{equation}\label{eq:2U-HF-ub}
    2 U_q(m,\theta_{m,q}) = m^\top H_F(\theta_{m,q}, q) m - \frac{1}{4}
    \;\le\; m^\top H_F(\hat{\theta}, q) m - \frac{1}{4}
    \qquad \forall\,\hat{\theta} \in \mathcal{C}_n.
  \end{equation}
  \item Every solution $(m,\theta_{m,q},q)$ of~\eqref{eq:hyp-eq} obeys the Jensen lower bound
  \begin{equation}\label{eq:omega-jensen-lb}
    \tilde{\omega}^2 \;\ge\; L(1 - m_i, q) \qquad \forall\, i \in \{0,\dots,n-1\}.
  \end{equation}
  Moreover, $L(1 - m, q)$ is strictly decreasing and \emph{strictly convex} in $m \in (-\infty, 1)$ for every $q \in [0,1]$, and strictly increasing in $q \in [0,1]$ for every $m \in (-\infty, \frac{1}{2})$ (constant at $m = \frac{1}{2}$), with negative derivative
  \begin{equation}\label{eq:dL-dm}
    -\frac{\partial}{\partial m} L(1 - m, q)
    = 12\,\frac{(1-q)(1-m)^{-2} + q(1-m)^{-3}}{\big(2(1-q)(1-m)^{-1} + q(1-m)^{-2}\big)^{5/2}} > 0.
  \end{equation}
  \item \emph{(Energy--Jensen exclusion.)} If for some $i \in \{0,\dots,n-1\}$ and some trial configuration $\hat{\theta} \in \mathcal{C}_n$,
  \begin{equation}\label{eq:certE-ineq}
    (1 + 3q)\Big(m^\top H_F(\hat{\theta}, q) m - \frac{1}{4}\Big) + \left(1 - \sum_{k=0}^{n-1} m_k^2\right)
    \;<\; L(1 - m_i, q),
  \end{equation}
  then $(m,\theta_{m,q},q)$ cannot satisfy~\eqref{eq:hyp-eq}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $\eta_{q,1/8}(\theta) := \widetilde{W}_q(\sin\frac{\theta}{2}) + \frac{1}{2}\sin^2\frac{\theta}{2}$. Since $2\frac{d^2}{d\theta^2}\widetilde{W}_q(\sin\frac{\theta}{2}) = f_{2,q}(s)$ and $\frac{d^2}{d\theta^2}(\frac{1}{2}\sin^2\frac{\theta}{2}) = \frac{1}{4}(1 - 2s^2)$, we have for all $s \in (0,1]$ and $q \in [0,1]$:
\begin{align*}
  2 \eta_{q,1/8}''(\theta) &= f_{2,q}(s) + \frac{1 - 2s^2}{2}
  \ge f_{2,0}(s) + \frac{1 - 2s^2}{2} \\
  &= \frac{2 - s^2 + s^3 - 2s^5}{2s^3}
  = \frac{(1-s)(2 + 2s + s^2 + 2s^3 + 2s^4)}{2s^3} \ge 0.
\end{align*}
Hence every pairwise term of $F_{q,1/8}(m,\cdot)$ is convex on $(0,2\pi)$, making $F_{q,1/8}(m,\cdot)$ convex on $\mathcal{C}_n$. At any equilibrium $(m,\theta_{m,q},q)$, Lemma~\ref{lem:auto-com}(i) gives $I(m,\theta_{m,q}) = 1$ and $\nabla_\theta I = 0$, so $\nabla_\theta F_{q,1/8}(m,\theta_{m,q}) = \frac{1}{2}g + \frac{1}{8}\nabla_\theta I = 0$; convexity therefore yields~\eqref{eq:2U-HF-ub}.

(ii) Fix $i \in \{0,\dots,n-1\}$ and define probability weights $p_j := \frac{m_j}{1 - m_i}$ for $j \ne i$ ($\sum_{j \ne i} p_j = 1$). By Lemma~\ref{lem:auto-com}(i), $\sum_{j \ne i} p_j s_{ij}^2 = \frac{1}{2(1 - m_i)}$. Write $K_q(s) = \psi_q(s^2)$ where $\psi_q(x) := x^{-1/2}(1 - q + q x)^{-3/2} = \big[x^{1/3}(1 - q + q x)\big]^{-3/2}$ for $x \in (0,1]$. Putting $A := 1 - q + q x > 0$, direct differentiation gives $\psi_q'(x) = -\frac{1}{2}x^{-3/2}A^{-3/2} - \frac{3q}{2}x^{-1/2}A^{-5/2} < 0$ and $\psi_q''(x) = \frac{3}{4}x^{-5/2}A^{-3/2} + \frac{3q}{2}x^{-3/2}A^{-5/2} + \frac{15q^2}{4}x^{-1/2}A^{-7/2} > 0$. Thus $\psi_q$ is strictly convex on $(0,1]$, so Jensen's inequality gives
\begin{align*}
  \tilde{\omega}^2 = M_i = (1-m_i)\sum_{j \ne i} p_j \psi_q(s_{ij}^2)
  &\;\ge\; (1-m_i)\psi_q\!\left(\frac{1}{2(1-m_i)}\right) \\
  &= (1-m_i)\frac{(2(1-m_i))^{1/2}}{\big(1-q + \frac{q}{2(1-m_i)}\big)^{3/2}}
  = L(1 - m_i, q),
\end{align*}
establishing~\eqref{eq:omega-jensen-lb}. To prove strict convexity of $m \mapsto L(1 - m, q)$, set $t := 1 - m > 0$, $a := \frac{2(1-q)}{t} \ge 0$, $b := \frac{q}{t^2} \ge 0$, and $g(t) := a + b > 0$. Then $L(t,q) = 4 g(t)^{-3/2}$, $t g'(t) = -(a + 2b) < 0$ (giving~\eqref{eq:dL-dm}), and $t^2 g''(t) = 2a + 6b$. Differentiating twice gives
\[
  \frac{\partial^2}{\partial m^2} L(1 - m, q) = \frac{\partial^2}{\partial t^2}\big(4 g(t)^{-3/2}\big)
  = 6 g(t)^{-7/2}\left(\frac{5}{2} g'(t)^2 - g(t) g''(t)\right)
  = \frac{6 g(t)^{-7/2}}{t^2}\left(\frac{1}{2}a^2 + 2ab + 4b^2\right) > 0,
\]
since $a, b \ge 0$ and $a + b > 0$. Strict monotonicity in $q \in [0,1]$ for $m < \frac{1}{2}$ ($t > \frac{1}{2}$) is immediate since $\frac{2(1-q)}{t} + \frac{q}{t^2} = \frac{2}{t} - q\frac{2t-1}{t^2}$ is strictly decreasing in $q$ when $t > \frac{1}{2}$ (and independent of $q$ at $t = \frac{1}{2}$).

(iii) Combine~\eqref{eq:omega-energy-ub}, \eqref{eq:2U-HF-ub}, and~\eqref{eq:omega-jensen-lb}.
\end{proof}

\subsection{Universal angular gap bound \texorpdfstring{$\Delta_i \le \frac{2\pi}{3}$}{Delta\_i <= 2pi/3} and analytic \texorpdfstring{$n = 3$}{n = 3} uniqueness}\label{subsec:gap-n3}

\begin{theorem}[Universal gap bound $\Delta_i \le \frac{2\pi}{3}$ on $\Hy^2$]\label{thm:gap-bound}
Let $n \ge 3$ and let $(m,\theta,q) \in \Delta_{n-1}^\circ \times \mathcal{C}_n \times [0,1]$ satisfy~\eqref{eq:hyp-eq}. Then every consecutive angular gap $\Delta_i := \theta_{(i+1)\bmod n} - \theta_i$ (modulo $2\pi$) obeys
\begin{equation}\label{eq:gap-2pi3}
  \Delta_i \;\le\; \frac{2\pi}{3} \qquad \forall\, i \in \{0,\dots,n-1\},
\end{equation}
with equality $\Delta_i = \frac{2\pi}{3}$ for some $i$ if and only if $n = 3$ and $(m,\theta)$ is the equal-mass equilateral triangle.
\end{theorem}

\begin{proof}
Suppose for contradiction that some consecutive gap satisfies $\Delta \ge \frac{2\pi}{3}$. By rotational invariance, place the two endpoints of this gap symmetrically at $\theta_- := -\frac{\Delta}{2}$ and $\theta_+ := +\frac{\Delta}{2}$ (with masses $m_-, m_+ > 0$), so that every other body $k \notin \{-,+\}$ lies at an angle $u_k \in (\frac{\Delta}{2}, 2\pi - \frac{\Delta}{2})$. Notice first that $\Delta < \pi$: otherwise all bodies lie in the closed semicircle $[\frac{\pi}{2}, \frac{3\pi}{2}]$ with at least one body strictly inside $(\frac{\pi}{2}, \frac{3\pi}{2})$, making $\sum_j m_j \cos\theta_j < 0$ and contradicting Lemma~\ref{lem:auto-com}(i). Thus $a := \frac{\Delta}{2} \in [\frac{\pi}{3}, \frac{\pi}{2})$, so $\cos a > 0$ and $T_q(\Delta) = T_q(2a) > 0$.

By definition, $T_- = m_+ T_q(\Delta) + \sum_{k \notin \{-,+\}} m_k T_q(u_k + a) = 0$ and $T_+ = -m_- T_q(\Delta) + \sum_{k \notin \{-,+\}} m_k T_q(u_k - a) = 0$. Forming the linear combination of $T_+ - T_- = 0$ and the horizontal center-of-mass equation $\sum_{j=0}^{n-1} m_j \cos\theta_j = 0$,
\[
  0 = \frac{T_+ - T_-}{T_q(\Delta)} + \frac{1}{\cos a}\sum_{j=0}^{n-1} m_j \cos\theta_j,
\]
we compute the coefficient of each mass:
\begin{itemize}[leftmargin=2em, itemsep=0pt, topsep=2pt, parsep=0pt]
  \item coefficient of $m_-$: $\frac{-T_q(\Delta)}{T_q(\Delta)} + \frac{\cos(-a)}{\cos a} = -1 + 1 = 0$;
  \item coefficient of $m_+$: $\frac{-T_q(\Delta)}{T_q(\Delta)} + \frac{\cos a}{\cos a} = -1 + 1 = 0$;
  \item coefficient of $m_k$ ($k \notin \{-,+\}$):
  \begin{equation}\label{eq:Bq-def}
    B_q(u_k; \Delta) := \frac{T_q(u_k - a) - T_q(u_k + a)}{T_q(2a)} + \frac{\cos u_k}{\cos a}.
  \end{equation}
\end{itemize}
Hence $\sum_{k \notin \{-,+\}} m_k B_q(u_k; \Delta) = 0$. We now prove in two elementary steps that $B_q(u; 2a) \ge 0$ for all $q \in [0,1]$, $a \in [\frac{\pi}{3}, \frac{\pi}{2})$, and $u \in (a, 2\pi - a)$, with equality if and only if $a = \frac{\pi}{3}$ and $u = \pi$. Because $T_q(2\pi - \phi) = -T_q(\phi)$ and $\cos(2\pi - u) = \cos u$, we have $B_q(2\pi - u; 2a) = B_q(u; 2a)$, so it suffices to consider $u \in (a, \pi]$. Set $\alpha := \frac{u - a}{2} \in (0, \frac{\pi - a}{2}]$ and $\beta := \frac{u + a}{2} \in (a, \frac{\pi + a}{2}]$, so $\beta - \alpha = a$ and $\alpha + \beta = u$.

\emph{Step 1: Monotonicity in $q$ ($\partial_q B_q(u; 2a) \ge 0$).} Using $\frac{\partial}{\partial q}\ln\frac{A_q(s_0)}{A_q(s)} = \frac{s_0^2 - s^2}{A_q(s_0) A_q(s)}$, we compute
\[
  \frac{\partial}{\partial q}\left(\frac{T_q(2\alpha) - T_q(2\beta)}{T_q(2a)}\right)
  = \frac{3}{2 A_q(\sin a) T_q(2a)}
  \left[T_q(2\alpha)\frac{\sin^2 a - \sin^2\alpha}{A_q(\sin\alpha)} - T_q(2\beta)\frac{\sin^2 a - \sin^2\beta}{A_q(\sin\beta)}\right].
\]
Since $u \le \pi$ and $a \ge \frac{\pi}{3}$, we have $0 < \alpha \le \frac{\pi - a}{2} \le \frac{\pi}{3} \le a < \frac{\pi}{2}$, so $T_q(2\alpha) > 0$ and $\sin^2 a - \sin^2\alpha \ge 0$.
\begin{itemize}[leftmargin=2em]
  \item If $\beta \le \frac{\pi}{2}$, then $T_q(2\beta) \ge 0$ and $a < \beta \le \frac{\pi}{2} \implies \sin^2 a - \sin^2\beta < 0$, so both terms in brackets are non-negative.
  \item If $\beta > \frac{\pi}{2}$, put $\gamma := \pi - \beta \in [\frac{\pi-a}{2}, \frac{\pi}{2})$, so $-T_q(2\beta) = +T_q(2\gamma) > 0$, $\sin\beta = \sin\gamma$, and $\alpha + \gamma = \pi - a$. If $\gamma \le a$, both bracketed terms are again non-negative. If $\gamma > a$, then $\alpha < a < \gamma < \frac{\pi}{2}$, whence $T_q(2\alpha) > T_q(2\gamma) > 0$ and $A_q(\sin\alpha)^{-1} \ge A_q(\sin\gamma)^{-1} > 0$ (equality at $q = 0$). Moreover, using $\sin^2\alpha + \sin^2\gamma = 1 - \cos(\gamma+\alpha)\cos(\gamma-\alpha) = 1 + \cos a\cos(\gamma-\alpha)$ and $\cos a \in (0,\frac{1}{2}]$,
  \[
    (\sin^2 a - \sin^2\alpha) - (\sin^2\gamma - \sin^2 a)
    = 1 - 2\cos^2 a - \cos a\cos(\gamma - \alpha)
    \ge (1 - 2\cos a)(1 + \cos a) \ge 0.
  \]
  Multiplying these three positive inequalities gives $T_q(2\alpha)\frac{\sin^2 a - \sin^2\alpha}{A_q(\sin\alpha)} > T_q(2\gamma)\frac{\sin^2\gamma - \sin^2 a}{A_q(\sin\gamma)}$, so $\partial_q B_q > 0$.
\end{itemize}
Hence $B_q(u; 2a) \ge B_0(u; 2a)$ for all $q \in [0,1]$.

\emph{Step 2: Exact positivity of $B_0(u; 2a)$.} Put $x := \cos a \in (0, \frac{1}{2}]$ and $y := \cos u \in [-1, x)$. Using the elementary identities $\cos\alpha\sin^2\beta - \cos\beta\sin^2\alpha = (\cos\alpha - \cos\beta)(1 + \cos\alpha\cos\beta)$, $\cos\alpha - \cos\beta = 2\sin\frac{u}{2}\sin\frac{a}{2} = \sqrt{(1-x)(1-y)}$, $\cos\alpha\cos\beta = \frac{x+y}{2}$, and $\sin\alpha\sin\beta = \frac{x-y}{2}$, we obtain
\[
  \cos a \cdot B_0(u; 2a)
  = \sin^2 a\!\left(\frac{\cos\alpha}{\sin^2\alpha} - \frac{\cos\beta}{\sin^2\beta}\right) + \cos u
  = \frac{2(1 - x^2)\sqrt{(1-x)(1-y)}\,(2 + x + y)}{(x - y)^2} + y.
\]
If $y \ge 0$, every term is strictly positive. If $y = -t$ with $t \in (0,1]$, the ratio of the positive term to $t$ factors as
\[
  \frac{2(1 - x^2)\sqrt{(1-x)(1+t)}\,(2 + x - t)}{t(x+t)^2}
  = 2(1 - x^2)\sqrt{1-x} \cdot \left(\frac{2(1+x)}{x+t} - 1\right) \cdot \sqrt{\frac{1}{t^2} + \frac{1}{t}} \cdot \frac{1}{x+t}.
\]
Each of the three $t$-dependent factors is strictly decreasing on $t \in (0,1]$, so the ratio attains its unique minimum over $t \in (0,1]$ at $t = 1$ ($u = \pi$), where $(1+x)^2$ cancels identically to leave
\[
  \frac{2(1-x^2)\sqrt{2(1-x)}\,(1+x)}{(1+x)^2} = 2\sqrt{2}\,(1-x)^{3/2} \;\ge\; 2\sqrt{2}\left(\frac{1}{2}\right)^{3/2} = 1,
\]
with equality if and only if $x = \frac{1}{2}$ ($\Delta = \frac{2\pi}{3}$) and $t = 1$ ($u = \pi$).

Returning to $\sum_{k \notin \{-,+\}} m_k B_q(u_k; \Delta) = 0$ with $m_k > 0$, we conclude that $\Delta > \frac{2\pi}{3}$ is impossible, and $\Delta = \frac{2\pi}{3}$ forces every $u_k = \pi$, so there can be only one remaining body ($n = 3$) forming the equilateral triangle $\theta = (\frac{2\pi}{3}, \frac{4\pi}{3}, 2\pi)$. The radial equations $M_i = \tilde{\omega}^2$ at the equilateral triangle read $(1 - m_i) K_q(\frac{\sqrt{3}}{2}) = \tilde{\omega}^2$, forcing $m_0 = m_1 = m_2 = \frac{1}{3}$.
\end{proof}

\begin{corollary}[Purely analytic full-radius uniqueness on $\Hy^2$ for $n = 3$]\label{cor:hyp-n3}
For $n = 3$ and every $R \in (0,\infty)$ (and in the limiting cases $q = 0, 1$), the equal-mass equilateral triangle is the unique concentric co-circular elliptic relative equilibrium on $\Hy^2$.
\end{corollary}

\begin{proof}
Since $\Delta_0 + \Delta_1 + \Delta_2 = 2\pi$, at least one gap satisfies $\Delta_i \ge \frac{2\pi}{3}$. By Theorem~\ref{thm:gap-bound}, $\Delta_i = \frac{2\pi}{3}$ and the configuration must be the equal-mass equilateral triangle.
\end{proof}

\begin{remarkx}[Relation to earlier $n = 3$ results]
For isosceles triangles the conclusion of Corollary~\ref{cor:hyp-n3} is~\cite[Theorem~4]{Diacu2015}, and the scalene case was stated in~\cite[Theorem~3]{Diacu2012TAMS} (see Section~\ref{sec:intro} for the status of that proof, and~\cite{DiacuZhu2020}). The argument above treats all triangles at once and uses only Theorem~\ref{thm:gap-bound}.
\end{remarkx}

\subsection{Exact all-\texorpdfstring{$n$}{n} dipole/antipodal spectral negativity and positive-curvature contrast on \texorpdfstring{$\Sp^2$}{S2}}\label{subsec:local-and-S2}

At the equal-mass regular $n$-gon ($m = \frac{1}{n}\1$, $\theta_j = \frac{2\pi(j+1)}{n}$), the reduced radial map $M_{\mathrm{red}}(m, q) := M(m, \theta_{m,q}, q)$ has Jacobian $D_m M_{\mathrm{red}} = D_m M - C H_\theta^+ B$, where all four matrices are circulant. On the $k$-th real Fourier mode ($1 \le k \le \lfloor n/2 \rfloor$, $\phi_r := \frac{\pi r}{n}$, $s_r := \sin\phi_r$, $c_r := \cos\phi_r$), $D_m M_{\mathrm{red}}$ acts as multiplication by the real eigenvalue
\begin{equation}\label{eq:reg-lam-k}
  \lambda_k(n,q) := d_k - \frac{c_k b_k}{h_k},
\end{equation}
where $d_k = \sum_{r=1}^{n-1} K_q(s_r)\cos(2k\phi_r)$, $b_k = \frac{1}{n}\sum_{r=1}^{n-1} T_q(2\phi_r)\sin(2k\phi_r)$, $h_k = \frac{2}{n^2}\sum_{r=1}^{n-1} f_{2,q}(s_r)\sin^2(k\phi_r) > 0$, and $c_k = \frac{1}{2n}\sum_{r=1}^{n-1}\big(1 + \frac{3q s_r^2}{A_q(s_r)}\big)T_q(2\phi_r)\sin(2k\phi_r)$.

\begin{proposition}[Exact dipole and antipodal spectral negativity for all $n \ge 3$ and $q \in {[0,1]}$]\label{prop:dipole-rigidity}
For every $n \ge 3$ and every $q \in [0,1]$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item Setting $S_0 := \sum_{r=1}^{n-1} K_q(s_r)$, $S_2 := \sum_{r=1}^{n-1} s_r^2 K_q(s_r) \in (0, S_0)$, and $S_q := \sum_{r=1}^{n-1} \frac{3q s_r^2(1-s_r^2)}{A_q(s_r)}K_q(s_r) \ge 0$, the dipole ($k = 1$) eigenvalue satisfies the exact closed-form identity
  \begin{equation}\label{eq:lam1-exact}
    \lambda_1(n,q) = -\frac{S_0(S_2 + S_q)}{2 S_0 - S_2 + S_q} \;<\; 0.
  \end{equation}
  \item If $n$ is even, the antipodal ($k = n/2$) eigenvalue satisfies $b_{n/2} = c_{n/2} = 0$ and $\lambda_{n/2}(n,q) = d_{n/2} = \sum_{r=1}^{n-1}(-1)^r K_q(s_r) < 0$.
\end{enumerate}
In particular, Proposition~\ref{prop:dipole-rigidity} covers all Fourier modes $1 \le k \le \lfloor n/2 \rfloor$ (hence establishes full local rigidity of the regular $n$-gon) for $n \in \{3, 4\}$, whereas for $n \ge 5$ intermediate modes $2 \le k < n/2$ require separate treatment (certified globally near the regular $n$-gon for $n = 5, 6$ in Section~\ref{sec:hyp-cap}).
\end{proposition}

\begin{proof}
(i) At $k = 1$, $\cos(2\phi_r) = 1 - 2s_r^2$ and $\sin(2\phi_r) = 2 s_r c_r$, so $T_q(2\phi_r)\sin(2\phi_r) = 2 c_r^2 K_q(s_r) = 2(1-s_r^2)K_q(s_r)$ and $2 f_{2,q}(s_r)s_r^2 = (2 - s_r^2)K_q(s_r) + \frac{3q s_r^2(1-s_r^2)}{A_q(s_r)}K_q(s_r)$. Summing over $r = 1,\dots,n-1$ gives $d_1 = S_0 - 2 S_2$, $n b_1 = 2(S_0 - S_2)$, $n c_1 = S_0 - S_2 + S_q$, and $n^2 h_1 = 2 S_0 - S_2 + S_q$. Therefore
\[
  d_1(n^2 h_1) - (n c_1)(n b_1)
  = (S_0 - 2 S_2)(2 S_0 - S_2 + S_q) - 2(S_0 - S_2)(S_0 - S_2 + S_q)
  = -S_0(S_2 + S_q) < 0,
\]
yielding~\eqref{eq:lam1-exact}. (ii) For even $n = 2\ell$ and $k = \ell$, $\sin(\pi r) = 0$ gives $b_\ell = c_\ell = 0$. Since $r \mapsto K_q(\sin\frac{\pi r}{n})$ is strictly decreasing on $r = 1,\dots,\ell$ and symmetric under $r \leftrightarrow n - r$, pairing $r$ with $n - r$ for $1 \le r \le \ell - 1$ yields
\[
  d_\ell = 2\sum_{r=1}^{\ell-1}(-1)^r K_q(s_r) + (-1)^\ell K_q(s_\ell) < 0,
\]
as grouping consecutive pairs leaves $-K_q(s_\ell) < 0$ when $\ell$ is odd and $-(2K_q(s_{\ell-1}) - K_q(s_\ell)) < 0$ when $\ell$ is even.
\end{proof}

\begin{proposition}[Closed-form rigidity breaking on $\Sp^2$ at $n = 3$]\label{prop:S2-break}
On the unit sphere $\Sp^2$ ($\kappa = +1$, potential $\sum_{i<j} m_i m_j \cot d_{ij}$), a co-circular elliptic relative equilibrium on a latitude circle of radius $\rho = \sin R \in (0,1)$ obeys~\eqref{eq:hyp-eq} with $A_q(s)$ replaced by $1 - \rho^2 s^2$ (corresponding to $q = -\rho^2/(1-\rho^2) < 0$). Placing masses $(m_0, m_1, m_2)$ with $m_0 = m_1$ and $m_2 = 1 - 2m_0 > 0$ at $(\theta_0, \theta_1, \theta_2) = (-a, a, \pi)$ ($a \in (0, \frac{\pi}{2})$) yields a non-regular isosceles relative equilibrium if and only if $w := \sin^2(a/2) \in (0, \frac{1}{2}) \setminus \{\frac{1}{4}\}$ satisfies
\begin{equation}\label{eq:S2-quad}
  4\rho^2 w^2 - 3\rho^2 w + 1 - \rho^2 = 0,
  \qquad\text{with}\qquad
  \frac{m_2}{m_0} = 2\cos a = 2(1 - 2w).
\end{equation}
While the existence and bifurcation of such non-regular spherical isosceles equilibria were established by Diacu~\cite{Diacu2015} (Theorem~3; see also~\cite{Zhu2014}), the quadratic characterization~\eqref{eq:S2-quad} yields an elementary derivation of the exact five-regime count of strictly positive-mass non-regular isosceles equilibria on the latitude circle of radius $\rho \in (0,1)$:
\begin{itemize}[leftmargin=2em, itemsep=1pt, topsep=2pt]
  \item $0$ for $\rho \in (0, \frac{4}{5})$ and at the critical value $\rho = \sqrt{\frac{2}{3}}$ (where the two roots $w = \frac{1}{4}$ and $w = \frac{1}{2}$ correspond to the regular equilateral triangle and zero mass $m_2 = 0$, respectively);
  \item $1$ at the saddle-node threshold $\rho = \frac{4}{5}$ (double root $w = \frac{3}{8}$, $\cos a = \frac{1}{4}$, $m_2/m_0 = \frac{1}{2}$);
  \item $2$ for $\rho \in (\frac{4}{5}, \sqrt{\frac{2}{3}})$, given by $w_\pm = \frac{3\rho \pm \sqrt{25\rho^2 - 16}}{8\rho} \in (\frac{1}{4}, \frac{1}{2})$;
  \item $1$ for $\rho \in (\sqrt{\frac{2}{3}}, 1)$, given by $w_- \in (0, \frac{1}{4})$ (while $w_+ > \frac{1}{2}$ violates $m_2 > 0$).
\end{itemize}
In particular, at $\rho = \frac{9}{10} \in (\sqrt{\frac{2}{3}}, 1)$,
\begin{equation}\label{eq:S2-exact-09}
  \cos a = \frac{9 + 5\sqrt{17}}{36} \approx 0.822654,
  \qquad
  \frac{m_2}{m_0} = \frac{9 + 5\sqrt{17}}{18} \approx 1.645307
\end{equation}
($a \approx 0.604733648454\,\mathrm{rad}$) gives an exact non-regular isosceles relative equilibrium on $\Sp^2$.
\end{proposition}

\begin{proof}
At $(\theta_0, \theta_1, \theta_2) = (-a, a, \pi)$ with $m_0 = m_1$, the half-angle sines are $s_{01} = \sin a$ and $s_{02} = s_{12} = \cos(a/2)$, with $K_{\Sp^2}(s) = s^{-1}(1 - \rho^2 s^2)^{-3/2}$ and $T_{\Sp^2}(2\phi) = \cot\phi\, K_{\Sp^2}(\sin\phi)$. By symmetry, $T_2 = 0$ and $M_0 = M_1$ hold automatically; tangential balance $T_1 = 0$ reads $m_2/m_0 = T_{\Sp^2}(2a)/T_{\Sp^2}(\pi - a) = \frac{\cos a}{1 - \cos a}\frac{K_{\Sp^2}(\sin a)}{K_{\Sp^2}(\cos(a/2))}$, while radial balance $M_0 = M_2$ reads $m_2/m_0 = 2 - \frac{K_{\Sp^2}(\sin a)}{K_{\Sp^2}(\cos(a/2))}$. Put $w := \sin^2(a/2) \in (0,\frac{1}{2})$ (so $1 - \cos a = 2w$, $\cos a = 1 - 2w > 0$, $\cos^2(a/2) = 1 - w$, and $\sin^2 a = 4w(1-w)$). Equating the two expressions for $m_2/m_0$ gives $\frac{1}{2w}\frac{K_{\Sp^2}(\sin a)}{K_{\Sp^2}(\cos(a/2))} = 2$, i.e.,
\[
  \frac{K_{\Sp^2}(\sin a)}{K_{\Sp^2}(\cos(a/2))} = 4w,
  \qquad\text{whence}\qquad
  \frac{m_2}{m_0} = 2(1 - 2w) = 2\cos a > 0
\]
(which automatically enforces the zero-center-of-mass condition $2m_0\cos a - m_2 = 0$). Substituting $K_{\Sp^2}(\sin a) / K_{\Sp^2}(\cos(a/2)) = \frac{1}{2\sqrt{w}}\big(\frac{1 - \rho^2(1-w)}{1 - 4\rho^2 w(1-w)}\big)^{3/2}$ into $\frac{K_{\Sp^2}(\sin a)}{K_{\Sp^2}(\cos(a/2))} = 4w$, raising both sides to the $2/3$ power, and clearing denominators yields the exact cubic factorization
\[
  1 - \rho^2(1 - w) - 4w\big(1 - 4\rho^2 w(1-w)\big)
  = -(4w - 1)\big(4\rho^2 w^2 - 3\rho^2 w + 1 - \rho^2\big) = 0.
\]
The root $w = \frac{1}{4}$ is the regular equilateral triangle $a = \frac{\pi}{3}$. Setting $P_\rho(w) := 4\rho^2 w^2 - 3\rho^2 w + 1 - \rho^2$, we have discriminant $\rho^2(25\rho^2 - 16)$, axis of symmetry $w = \frac{3}{8}$ with $P_\rho(\frac{3}{8}) = 1 - \frac{25}{16}\rho^2$, and exact values
\[
  P_\rho(0) = 1 - \rho^2 > 0,
  \qquad
  P_\rho\!\left(\frac{1}{4}\right) = P_\rho\!\left(\frac{1}{2}\right) = 1 - \frac{3}{2}\rho^2,
  \qquad
  P_\rho(1) = 1 > 0.
\]
Checking the signs across $\rho \in (0,1)$ immediately yields the complete five-regime classification above (in particular, at $\rho = \frac{4}{5}$, $P_{4/5}(w) = \frac{64}{25}(w - \frac{3}{8})^2$, while at $\rho = \sqrt{\frac{2}{3}}$, $P_{\sqrt{2/3}}(w) = \frac{8}{3}(w - \frac{1}{4})(w - \frac{1}{2})$ has no roots in $(0,\frac{1}{2})\setminus\{\frac{1}{4}\}$), as well as the closed-form root~\eqref{eq:S2-exact-09} at $\rho = \frac{9}{10}$ (independently cross-checked in $256$-bit GNU~MPFR in \texttt{verify\_hyp\_boost.cpp}).
\end{proof}

\begin{remarkx}[Comparison with Diacu's Theorem~3]
In~\cite[Theorem~3]{Diacu2015} the parallel circle is labelled by its distance $r = \cos R = \sqrt{1 - \rho^2}$ from the equatorial plane, so the thresholds $\rho = \frac{4}{5}$ and $\rho = \sqrt{\frac{2}{3}}$ are Diacu's $r = \frac{3}{5}$ and $r = \frac{\sqrt{3}}{3}$, and the regime counts of Proposition~\ref{prop:S2-break} agree with~\cite[Theorem~3]{Diacu2015} for every $r \ne \frac{\sqrt{3}}{3}$. The single difference is the endpoint $r = \frac{\sqrt{3}}{3}$, which~\cite[Theorem~3(i)]{Diacu2015} lists among the radii with a unique shape: there the two roots of $P_\rho$ are $w = \frac{1}{4}$ (the equilateral triangle) and $w = \frac{1}{2}$ ($m_2 = 0$), so under our convention (non-equilateral, strictly positive masses) the count is zero. Proposition~\ref{prop:S2-break} is therefore an elementary re-derivation, inside the $q$-parameter model, of a known classification rather than a new result.
\end{remarkx}

\section{Shared Certified Angle-Locking Framework}\label{sec:angle-lock}

Throughout Sections~\ref{sec:angle-lock}--\ref{sec:euc7}, closed real intervals are denoted $J = [\underline{J}, \overline{J}]$, with midpoint $\operatorname{mid}(J) := \frac{1}{2}(\underline{J} + \overline{J})$, radius $\operatorname{rad}(J) := \frac{1}{2}(\overline{J} - \underline{J})$, and magnitude $\abs{J}_{\max} := \max(\abs{\underline{J}}, \abs{\overline{J}})$. To avoid collision with the radial force $M_i$ of~\eqref{eq:hyp-eq}, the interval enclosure of the $j$-th mass $m_j(z)$ over a parameter box $Z$ is denoted $[m_j](Z) = [\underline{m}_j(Z), \overline{m}_j(Z)]$, reserving capital $M_i$ strictly for radial forces. Both computer-assisted proofs in Sections~\ref{sec:hyp-cap} and~\ref{sec:euc7} require rigorous, $O(h^2)$-tight interval enclosures of the unique equilibrium angles $\theta_{m(z),q} \in \mathcal{C}_n$ uniformly across a parameter box $Z \times Q \subset \R^{n-1} \times [0,1]$ (with $Q = \{0\}$ fixed in the Euclidean case). Given any heuristic float candidate midpoint $\hat{\theta}_{\mathrm{mid}} \in \mathcal{C}_n$ and sensitivity matrices $K_z \in \R^{n \times (n-1)}$, $K_q \in \R^n$ (with last row zero), define the affine predictor
\begin{equation}\label{eq:affine-pred}
  \hat{\theta}(z,q) := \hat{\theta}_{\mathrm{mid}} + K_z(z - z_{\mathrm{mid}}) + K_q(q - q_{\mathrm{mid}}),
  \qquad
  \hat{\phi}_{ij}(z,q) := \frac{\hat{\theta}_j(z,q) - \hat{\theta}_i(z,q)}{2}.
\end{equation}
To enclose the tangential gradient $G_i(z,q) := m_i(z)\, T_i(m(z), \hat{\theta}(z,q), q) \in \1^\perp$ without common-factor mass wrapping bloat when some $m_i$ is small, we factor out $m_i(z)$ and expand $T_i(z,q) = \sum_{j \ne i} m_j(z)\, T_q(2\hat{\phi}_{ij}(z,q))$ about $(z_{\mathrm{mid}}, q_{\mathrm{mid}})$ to second order via the exact edgewise Taylor expansion with Lagrange remainder. Writing $\delta x := (\delta z, \delta q)^\top \in \R^n$, $\delta m_j = \sum_{a=0}^{n-2} U_{aj}\delta z_a$, $\phi_0 := \hat{\phi}_{ij}(z_{\mathrm{mid}}, q_{\mathrm{mid}})$, and $\Delta\phi_{ij} := \hat{\phi}_{ij}(z,q) - \phi_0 = \sum_{a=0}^{n-1} \sigma_{ij,a}\delta x_a$ (where $\sigma_{ij,a} = \frac{1}{2}(K_{z,ja}-K_{z,ia})$ for $a < n-1$ and $\sigma_{ij,n-1} = \frac{1}{2}(K_{q,j}-K_{q,i})$), differentiating $T_q(2\phi) = \cos\phi\, \sin^{-2}\phi\, A_q(\sin\phi)^{-3/2}$ yields ($s := \sin\phi$, $A := A_q(s)$):
\begin{align}
  \partial_\phi T_q(2\phi) &= -2 f_{2,q}(s), \qquad
  \partial_q T_q(2\phi) = \frac{3}{2}\frac{\cos^3\phi}{s^2 A^{5/2}}, \label{eq:T-d1} \\
  \partial_{\phi\phi} T_q(2\phi) &= \cos\phi\left(\frac{6 - s^2}{s^4 A^{3/2}} + \frac{9q}{s^2 A^{5/2}} + \frac{15q^2(1-s^2)}{A^{7/2}}\right), \label{eq:T-dpp} \\
  \partial_{\phi q} T_q(2\phi) &= -\frac{3}{2}(1-s^2)\left(\frac{2 + s^2}{s^3 A^{5/2}} + \frac{5q(1-s^2)}{s A^{7/2}}\right), \qquad
  \partial_{qq} T_q(2\phi) = \frac{15}{4}\frac{\cos^5\phi}{s^2 A^{7/2}}. \label{eq:T-dpq-dqq}
\end{align}
Because every bracketed positive factor in~\eqref{eq:T-dpp} and~\eqref{eq:T-dpq-dqq} is strictly decreasing in $s \in (0,1]$ and strictly increasing in $q \in [0,1]$ for $s \in (0,1)$ (and constant at $s = 1$), all three second derivatives admit tight monotone interval enclosures over $\Phi_{ij} \times Q$. Substituting $T_q(2\hat{\phi}_{ij}) = T_{q_0}(2\phi_0) + T_{\phi,0}\Delta\phi_{ij} + T_{q,0}\delta q + R_0 + (R_{\mathrm{true}} - R_0)$ (where $R_0 := \frac{1}{2} T_{\phi\phi,0}\Delta\phi_{ij}^2 + T_{\phi q,0}\Delta\phi_{ij}\delta q + \frac{1}{2} T_{qq,0}\delta q^2$ and $R_{\mathrm{true}}$ evaluates the same quadratic form at an intermediate point $\xi \in \Phi_{ij} \times Q$) into $m_j(z)\, T_q(2\hat{\phi}_{ij}) = (m_{\mathrm{mid},j} + \delta m_j) T_q(2\hat{\phi}_{ij})$ and summing over $j \ne i$ yields the exact decomposition
\begin{equation}\label{eq:factored-Taylor2}
  T_i(z,q) \;\in\; T_i(z_{\mathrm{mid}},q_{\mathrm{mid}})
    + \sum_{a=0}^{n-1} c_{i,a}^{(1)}\,\delta x_a
    + \sum_{0 \le a \le b \le n-1} Q_{2,i,ab}\,\delta x_a \delta x_b
    + \mathrm{Rem}_{3,i},
\end{equation}
where: (a) the first-order midpoint coefficients $c_{i,a}^{(1)}$ cancel to $\approx 10^{-15}$ by construction of $(K_z, K_q)$ (and are retained rigorously as interval enclosures in the evaluation of~\eqref{eq:factored-Taylor2}, never discarded); (b) the exact midpoint quadratic coefficients $Q_{2,i,ab}$ (combining $\delta m_j(T_{\phi,0}\Delta\phi_{ij} + T_{q,0}\delta q)$ and $m_{\mathrm{mid},j} R_0$) are summed across all $j \ne i$ before multiplying by $\delta x_a \delta x_b$, capturing inter-edge curvature cancellation; and (c) $\mathrm{Rem}_{3,i} := \sum_{j \ne i} \pm\big(m_{\mathrm{mid},j}(R_{\mathrm{true}} - R_0) + \delta m_j R_{\mathrm{true}}\big)$ is a pure $O(h^3)$ Lagrange remainder. Multiplying~\eqref{eq:factored-Taylor2} by $[m_i](Z)$ gives an $O(h^2)$-tight enclosure of $G_i(z,q)$ (eliminating a $>20\times$ wrapping overestimation of first-order MVT on interior $6$D boxes for $\Hy^2$, while for Euclidean $n = 7$ at fixed $q = 0$ the simpler first-order MVT enclosure already suffices). We pair~\eqref{eq:factored-Taylor2} with two exact strong-convexity ball-locking criteria.

\begin{proposition}[Normalized graph-Laplacian rank-$1$ shift Cholesky angle locking]\label{prop:norm-lap-lock}
Let $Z \times Q \subset \R^{n-1} \times [0,1]$ satisfy $m_j(z) > 0$ and $\hat{\theta}(z,q) \in \mathcal{C}_n$ on $Z \times Q$. Fix positive real weights $d_0^2, \dots, d_{n-1}^2 > 0$ and set $D := \diag(d_0,\dots,d_{n-1})$. Suppose:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $\norm{D^{-1} G(z,q)}_2 = \left(\sum_{i=0}^{n-1} G_i(z,q)^2 / d_i^2\right)^{1/2} \le g_{D,\mathrm{hi}}$ for all $(z,q) \in Z \times Q$;
  \item there exist $\rho_D > 0$ and $\alpha_D \in (0,1)$ with $g_{D,\mathrm{hi}} < \alpha_D \rho_D$ such that, setting $\delta\theta_{ij} := \rho_D\sqrt{d_i^{-2} + d_j^{-2}}$, every padded half-angle interval $\Phi_{ij}^{\rho_D}(z,q) := [\hat{\phi}_{ij}(z,q) - \frac{1}{2}\delta\theta_{ij},\; \hat{\phi}_{ij}(z,q) + \frac{1}{2}\delta\theta_{ij}]$ lies strictly inside $(0,\pi)$;
  \item defining positive lower edge weights $W_{ij}^{\mathrm{lo}} \le \min_{Z \times Q,\, \phi \in \Phi_{ij}^{\rho_D}} m_i(z) m_j(z) f_{2,q}(\sin\phi)$ and the symmetric graph Laplacian $H^{\mathrm{lo}} := \sum_{i<j} W_{ij}^{\mathrm{lo}}(e_i - e_j)(e_i - e_j)^\top$, the rank-$1$ shifted $n \times n$ matrix
  \begin{equation}\label{eq:norm-lap-mat}
    M_{\mathrm{shift}} := H^{\mathrm{lo}} + \frac{1}{\sum_{k=0}^{n-1} d_k^2}\, (d^2)(d^2)^\top - \alpha_D D^2 \;\succ\; 0
  \end{equation}
  is strictly positive definite (certified by outward-rounded interval Cholesky factorization with strictly positive diagonal pivots).
\end{enumerate}
Then for every $(z,q) \in Z \times Q$, the unique shift representative $\tilde{\theta}_{m,q} := \theta_{m,q} + c\1$ satisfying $\sum_{i=0}^{n-1} d_i^2 (\tilde{\theta}_{m,q,i} - \hat{\theta}_i) = 0$ obeys $\norm{D(\tilde{\theta}_{m,q} - \hat{\theta}(z,q))}_2 < \rho_D$, and hence every pairwise arc satisfies
\begin{equation}\label{eq:pair-arc-lock}
  \abs{\big(\theta_{m,q,j} - \theta_{m,q,i}\big) - \big(\hat{\theta}_j(z,q) - \hat{\theta}_i(z,q)\big)} < \delta\theta_{ij} = \rho_D\sqrt{d_i^{-2} + d_j^{-2}}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $(z,q) \in Z \times Q$ and consider the weighted ball $B_D := \{\theta \in \R^n : \sum_i d_i^2(\theta_i - \hat{\theta}_i) = 0,\; \norm{D(\theta - \hat{\theta})}_2 \le \rho_D\}$. For any $\theta \in B_D$, putting $v := \theta - \hat{\theta}$ and applying Cauchy--Schwarz yields $\abs{v_j - v_i} = \abs{\frac{d_j v_j}{d_j} - \frac{d_i v_i}{d_i}} \le \norm{Dv}_2\sqrt{d_i^{-2} + d_j^{-2}} \le \delta\theta_{ij}$, so $\frac{1}{2}(\theta_j - \theta_i) \in \Phi_{ij}^{\rho_D} \subset (0,\pi)$ and $B_D \subset \widetilde{\mathcal{C}}_n$. By Loewner monotonicity of graph Laplacians, $H_\theta(m,\theta,q) \succeq H^{\mathrm{lo}}$ everywhere on $B_D$. For any $u \in \R^n \setminus \{0\}$ with $\sum_i d_i^2 u_i = 0$, we have $(d^2)^\top u = 0$, so~\eqref{eq:norm-lap-mat} gives $u^\top H_\theta u \ge u^\top H^{\mathrm{lo}} u = u^\top M_{\mathrm{shift}} u + \alpha_D\norm{Du}_2^2 > \alpha_D\norm{Du}_2^2$.

Suppose for contradiction that $r := \norm{D(\tilde{\theta}_{m,q} - \hat{\theta})}_2 \ge \rho_D$. Put $u := (\tilde{\theta}_{m,q} - \hat{\theta})/r$ (so $\sum_i d_i^2 u_i = 0$, $\norm{Du}_2 = 1$) and $h(t) := 2 U_q(m, \hat{\theta} + t u)$ on $[0,r]$. By strict convexity of $U_q$ on the slice $\sum_i d_i^2(\theta_i - \hat{\theta}_i) = 0$ and optimality at $t = r$, $h'(\rho_D) \le h'(r) = 0$. On the other hand, $\hat{\theta} + t u \in B_D$ for $t \in [0,\rho_D]$ gives $h''(t) = u^\top H_\theta u > \alpha_D$, while $\abs{h'(0)} = \abs{(Du)^\top(D^{-1} G)} \le \norm{Du}_2\norm{D^{-1} G}_2 \le g_{D,\mathrm{hi}}$. Thus $h'(\rho_D) = h'(0) + \int_0^{\rho_D} h''(t)\,dt > -g_{D,\mathrm{hi}} + \alpha_D \rho_D > 0$, a contradiction. Hence $\norm{D(\tilde{\theta}_{m,q} - \hat{\theta})}_2 < \rho_D$, and~\eqref{eq:pair-arc-lock} follows by Cauchy--Schwarz.
\end{proof}

Choosing $d_i^2$ as the estimated vertex degree of $H_\theta$ completely removes mass-ratio ill-conditioning when some $m_i$ is small while preserving the full unpinned $\1^\perp$ algebraic connectivity. We also record the unscaled circulant DFT lower bound (used for the spectral scalar $\alpha_{\mathrm{lo}}$ in Certificate~O of Section~\ref{sec:hyp-cap} and throughout the Euclidean $n = 7$ proof of Section~\ref{sec:euc7}):

\begin{proposition}[Circulant DFT strong-convexity bound]\label{prop:circ-lock}
For any $n \ge 3$, any $(m,\theta,q) \in \Delta_{n-1}^\circ \times \widetilde{\mathcal{C}}_n \times [0,1]$ with $\phi_{ij} = \frac{1}{2}(\theta_j - \theta_i)$, and any positive numbers $w_s > 0$ ($1 \le s \le \lfloor n/2 \rfloor$) satisfying $m_i m_j f_{2,q}(\sin\phi_{ij}) \ge w_s$ whenever $\min(j-i, n-(j-i)) = s$, the Hessian $H_\theta(m,\theta,q) = 2 D_\theta^2 U_q(m,\theta)$ satisfies $H_\theta|_{\1^\perp} \succeq \alpha_{\mathrm{lo}} I_{\1^\perp}$, where
\begin{equation}\label{eq:circ-alpha-lo}
  \alpha_{\mathrm{lo}} := \min_{1 \le k \le \lfloor n/2 \rfloor} \sum_{s=1}^{\lfloor n/2 \rfloor} c_{k,s}^{(n)}\, w_s,
  \qquad
  c_{k,s}^{(n)} :=
  \begin{cases}
    2\sin^2\!\left(\frac{\pi k s}{n}\right), & 2s = n, \\
    4\sin^2\!\left(\frac{\pi k s}{n}\right), & 2s < n.
  \end{cases}
\end{equation}
In particular, setting $d_i^2 \equiv 1$ in Proposition~\ref{prop:norm-lap-lock} (with $\delta\theta_{ij} = \sqrt{2}\,\rho$): if for every $(z,q) \in Z \times Q$ the predicted gradient obeys $\norm{G(z,q)}_2 \le g_{\mathrm{hi}} < \alpha_{\mathrm{lo}}\,\rho$ while $\Phi_{ij}^\rho(z,q) \subset (0,\pi)$ and $m_i(z) m_j(z) f_{2,q}(\sin\phi) \ge w_s$ hold uniformly for all $\phi \in \Phi_{ij}^\rho(z,q)$ (hence throughout the Euclidean ball $\norm{\theta - \hat{\theta}(z,q)}_2 \le \rho$ in $\hat{\theta}(z,q) + \1^\perp$), then $\norm{\tilde{\theta}_{m,q} - \hat{\theta}(z,q)}_2 < \rho$.
\end{proposition}

\begin{proof}
Each step-$s$ unweighted circulant graph on $\Z_n$ has degree $2$ when $2s < n$ (Laplacian eigenvalue $2 - 2\cos\frac{2\pi ks}{n} = 4\sin^2\frac{\pi ks}{n}$) and degree $1$ when $2s = n$ (antipodal matching, Laplacian eigenvalue $1 - \cos(\pi k) = 2\sin^2\frac{\pi k}{2} = 2\sin^2\frac{\pi ks}{n}$). Summing over $s = 1,\dots,\lfloor n/2\rfloor$ and applying Loewner monotonicity yields $H_\theta|_{\1^\perp} \succeq \alpha_{\mathrm{lo}} I_{\1^\perp}$; the ball bound follows verbatim as in Proposition~\ref{prop:norm-lap-lock}.
\end{proof}

\section{Application I: Full-Radius Uniqueness on \texorpdfstring{$\Hy^2$ for $n = 4, 5, 6$}{H2 for n = 4, 5, 6}}\label{sec:hyp-cap}

We now specialize the compactified model of Section~\ref{sec:hyp-model} and the angle-locking framework of Section~\ref{sec:angle-lock} to prove Theorem~\ref{thm:hyp-main}(iii) for $n \in \{4,5,6\}$ uniformly over $q \in [0,1]$.

\subsection{Uniform analytic mass floors (\texorpdfstring{$n = 4, 5$}{n = 4, 5}) and dynamic Energy--Jensen (\texorpdfstring{$n = 6$}{n = 6})}\label{subsec:hyp-floors}

\begin{proposition}[Square negative definiteness and uniform mass floors for $n = 4, 5$]\label{prop:hyp-floors}
For every $q \in [0,1]$, the $4 \times 4$ matrix $H_F(\theta_{\mathrm{reg},4}, q)$ of~\eqref{eq:HF-def} at the regular square $\theta_{\mathrm{reg},4} = (\frac{\pi}{2}, \pi, \frac{3\pi}{2}, 2\pi)^\top$ satisfies
\begin{equation}\label{eq:HF4-negdef}
  H_F(\theta_{\mathrm{reg},4}, q)\big|_{\1^\perp} \;\preceq\; -\frac{1}{2}\, I_{\1^\perp}.
\end{equation}
Consequently, every concentric co-circular elliptic relative equilibrium $(m,\theta_{m,q},q)$ on $\Hy^2$ (for any $q \in [0,1]$) obeys the uniform strictly positive mass floors
\begin{equation}\label{eq:hyp-floors}
  m_i > 0.175 \quad (n = 4),
  \qquad\qquad
  m_i > 0.017 \quad (n = 5),
  \qquad\qquad \forall\, i \in \{0,\dots,n-1\}.
\end{equation}
\end{proposition}

\begin{proof}
At the regular square $\theta_{\mathrm{reg},4}$, the off-diagonal half-angle sines are $s_1 = s_3 = \frac{1}{\sqrt{2}}$ and $s_2 = 1$. Since $\widetilde{W}_q(1) = 0$, the first-row off-diagonal entries of the circulant matrix $H_F(\theta_{\mathrm{reg},4}, q)$ are $p_1 = p_3 = \widetilde{W}_q(\frac{1}{\sqrt{2}}) + \frac{1}{4}$ and $p_2 = \frac{1}{2}$. By circulant diagonalization on $\Z_4$, the eigenvalues of $H_F(\theta_{\mathrm{reg},4}, q)$ on $\1^\perp \subset \R^4$ are:
\begin{itemize}[leftmargin=2em, itemsep=0pt, topsep=2pt, parsep=0pt]
  \item mode $k = 1$ (multiplicity $2$): $2 p_1 \cos\frac{\pi}{2} + p_2\cos\pi = -\frac{1}{2}$ (identically independent of $q$);
  \item mode $k = 2$ (multiplicity $1$): $2 p_1 \cos\pi + p_2\cos(2\pi) = -2\widetilde{W}_q(\frac{1}{\sqrt{2}}) \le -2\widetilde{W}_0(\frac{1}{\sqrt{2}}) = -2(\sqrt{2} - 1) < -\frac{1}{2}$.
\end{itemize}
This establishes~\eqref{eq:HF4-negdef}. Hence for every probability vector $\tilde{m} \in \Delta_3$, writing $\tilde{m} = \frac{1}{4}\1 + v$ with $v \in \1^\perp$,
\begin{equation}\label{eq:sq-quad-ub}
  \tilde{m}^\top H_F(\theta_{\mathrm{reg},4}, q)\tilde{m}
  = \left(\frac{1}{4}\1\right)^\top H_F(\theta_{\mathrm{reg},4}, q)\left(\frac{1}{4}\1\right) + v^\top H_F(\theta_{\mathrm{reg},4}, q) v
  \;\le\; \frac{1}{2}\widetilde{W}_q\!\left(\frac{1}{\sqrt{2}}\right) + \frac{1}{4} =: \mathcal{A}_4(q).
\end{equation}
Suppose now that a solution at $n \in \{4,5\}$ has $m_i = x \le m_{\mathrm{floor},n}$ ($m_{\mathrm{floor},4} = 0.175$, $m_{\mathrm{floor},5} = 0.017$). By Cauchy--Schwarz on the remaining $n-1$ masses, $\sum_{k=0}^{n-1} m_k^2 \ge x^2 + \frac{(1-x)^2}{n-1}$, which decreases in $x$ on $[0, \frac{1}{n}]$ and thus satisfies $1 - \sum_{k=0}^{n-1} m_k^2 \le 1 - m_{\mathrm{floor},n}^2 - \frac{(1 - m_{\mathrm{floor},n})^2}{n-1}$.
\begin{itemize}[leftmargin=2em, itemsep=0pt, topsep=2pt, parsep=0pt]
  \item \emph{Case $n = 4$:} Combining~\eqref{eq:sq-quad-ub} with Lemma~\ref{lem:energy-jensen}(i) at $\hat{\theta} = \theta_{\mathrm{reg},4}$ gives $2 U_q(m,\theta_{m,q}) \le \mathcal{A}_4(q) - \frac{1}{4} = \frac{1}{2}\widetilde{W}_q(\frac{1}{\sqrt{2}})$.
  \item \emph{Case $n = 5$:} By cyclic relabeling (which preserves $\mathcal{C}_5$), assume the light body is $i = 4$. Place the $4$ remaining bodies (normalized as $\tilde{m}_j := m_j / (1-x) \in \Delta_3$, $j=0,1,2,3$) at the regular-square angles $\frac{\pi}{4} + \frac{2\pi j}{4}$ and body $4$ of mass $x$ at the midpoint $2\pi$. Every cross pair has angular separation at least $\frac{\pi}{4}$ (half-angle $\ge \frac{\pi}{8}$), so since $\widetilde{W}_q(s) + \frac{1}{2}s^2$ decreases in $s$ (its derivative is $-s^{-2} A_q(s)^{-3/2} + s \le -s^{-2} + s \le 0$ on $(0,1]$), every cross entry of $H_F$ is bounded above by $\mathcal{B}_4(q) := \widetilde{W}_q(\sin\frac{\pi}{8}) + \frac{1}{2}\sin^2\frac{\pi}{8}$. Hence
  \[
    2 U_q(m,\theta_{m,q}) \;\le\; (1-x)^2 \mathcal{A}_4(q) + 2x(1-x) \mathcal{B}_4(q) - \frac{1}{4} =: g_q(x) - \frac{1}{4}.
  \]
  On $[0, 0.017]$, $g_q''(x) = 2(\mathcal{A}_4(q) - 2 \mathcal{B}_4(q)) < 0$ and $g_q'(0.017) > 0$, so $g_q(x) \le g_q(0.017)$.
\end{itemize}
Partitioning $q \in [0,1]$ into $1000$ equal subintervals $[k/1000, (k+1)/1000]$, both our C11 verifier and our $256$-bit GNU~MPFR verifier rigorously certify~\eqref{eq:certE-ineq} (together with $2 \mathcal{B}_4(q) - \mathcal{A}_4(q) > 0$ and $g_q'(0.017) > 0$ for $n = 5$) on every subinterval, with minimum interval-subdivided margins $> 0.00137$ ($n = 4$) and $> 0.085$ ($n = 5$), contradicting equilibrium and proving~\eqref{eq:hyp-floors}.
\end{proof}

At $n = 6$, the regular-pentagon $H_F$ matrix is not globally negative definite near $q = 1$, so we impose no uniform analytic mass floor ($m_{\mathrm{floor},6} = 0$) and instead certify the entire zero-mass boundary $m_j \to 0^+$ dynamically per box via \emph{Certificate~E} (Lemma~\ref{lem:energy-jensen}(iii)). On a box $Z \times Q$, choosing $j^* := \arg\min_j \overline{m}_j(Z)$ and a candidate $\hat{\theta} \in \mathcal{C}_n$, we test two rigorous upper bounds on the Energy--Jensen difference
\[
  \mathcal{D}_E(z,q) := (1+3q)\Big(m(z)^\top H_F(\hat{\theta},q) m(z) - \frac{1}{4}\Big) + \Big(1 - \frac{1}{n} - \norm{z}_2^2\Big) - L(1 - m_{j^*}(z), q):
\]
By Lemma~\ref{lem:Wq-energy}(i), every entry $H_{F,ij}(\hat{\theta},q) = \widetilde{W}_q(\hat{s}_{ij}) + \frac{1}{2}\hat{s}_{ij}^2$ is non-decreasing in $q \in [0,1]$ (so $m^\top H_F(\hat{\theta},q) m \le m^\top H_F(\hat{\theta},\overline{Q}) m$ whenever $m_k \ge 0$), while by Lemma~\ref{lem:energy-jensen}(ii), $L(1 - m, q)$ is strictly decreasing in $m \in (-\infty,1)$ and strictly increasing in $q \in [0,1]$ for $m < \frac{1}{2}$. These monotonicities yield:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{Non-negative simplex clamp:} since every counterexample satisfies $m_k \in (0, \frac{1}{2})$, clamping $[m_k](Z)$ to $[0,\frac{1}{2}]$ and evaluating $(1+3q)$ and $H_F$ at $\overline{Q}$ (noting $m^\top H_F(\hat{\theta},\overline{Q})m - \frac{1}{4} \ge 2 U_q(m,\theta_{m,q}) > 0$ at any equilibrium by Lemma~\ref{lem:energy-jensen}(i)) and $L$ at $(\overline{m}_{j^*}(Z), \underline{Q})$ eliminates boxes straddling $m_{j^*} = 0$.
  \item \emph{Combined-gradient tangent bound:} by Lemma~\ref{lem:energy-jensen}(ii), $m \mapsto L(1-m, \underline{Q})$ is strictly convex on $(-\infty, 1)$, while $z \mapsto -\norm{z}_2^2$ is concave. At every candidate equilibrium $(z,q) \in Z \times Q$ (where $m_k(z) \in (0,\frac{1}{2})$, $m(z)^\top H_F(\hat{\theta},q) m(z) \le m(z)^\top H_F(\hat{\theta},\overline{Q}) m(z)$, and $m(z)^\top H_F(\hat{\theta},\overline{Q}) m(z) - \frac{1}{4} \ge 2 U_q(m,\theta_{m,q}) > 0$, with $m_{\mathrm{mid},j^*} < 1$), linearizing $-L(1-m,\underline{Q})$ and $-\norm{z}_2^2$ at the midpoint gives
  \begin{align*}
    \mathcal{D}_E(z,q) &\;\le\;
    (1 + 3 \overline{Q})\Big(m_{\mathrm{mid}}^\top H_F(\hat{\theta}, \overline{Q}) m_{\mathrm{mid}} - \frac{1}{4}\Big)
    + \Big(1 - \frac{1}{n} - \norm{z_{\mathrm{mid}}}_2^2\Big) - L(1 - m_{\mathrm{mid},j^*}, \underline{Q}) \\
    &\quad + \sum_{a=0}^{n-2}\Big(2(1 + 3 \overline{Q})(U H_F(\hat{\theta},\overline{Q}) m_{\mathrm{mid}})_a - 2 z_{\mathrm{mid},a} + \big(-\partial_m L(1 - m_{\mathrm{mid},j^*}, \underline{Q})\big) U_{a j^*}\Big)\delta z_a \\
    &\quad + (1 + 3 \overline{Q})\,\delta z^\top \big(U H_F(\hat{\theta}, \overline{Q}) U^\top\big)\delta z.
  \end{align*}
\end{enumerate}
On near-misses ($\overline{\mathcal{D}}_E < 0.60$ for $n \in \{4,5\}$, or $< 1.80$ for $n = 6$, with $\overline{Q} - \underline{Q} > 10^{-4}$), we partition $Q$ into $8$ contiguous bit-exact subintervals sharing endpoints and verify exclusion on all $8$ slices. On boundary boxes where $\min_j \underline{m}_j(Z) \le 10^{-5}$, we additionally test softened-mass ($\max(m_j, 0.05)$ renormalized) and regular-$n$-gon trial configurations $\hat{\theta}$.

At $n = 6$ near $q \to 1$ when one mass $m_k \to 0^+$ while the remaining five masses are bounded away from zero, the Jensen floor $L(1-m_k,q) \le 4$ loses an order of magnitude relative to the true radial acceleration $M_k \sim 30$. To eliminate this boundary seam without requiring $\underline{m}_k(Z) > 0$ or angle locking, we pair the same energy upper bound $\Omega_{\mathrm{hi}} \ge \tilde{\omega}^2$ from Certificate~E with a bipartite gap-sum exclusion:

\begin{proposition}[Bipartite log-convex gap-sum exclusion for $n = 6$ --- Certificate~G]\label{prop:certG}
For every $q \in [0,1]$, the function $\phi \mapsto \ln K_q(\sin\phi)$ is strictly convex on $(0,\pi)$. Consequently, let $Z \times Q \subset \R^5 \times [0,1]$ be a box on which $\tilde{\omega}^2 \le \Omega_{\mathrm{hi}}$ holds for every equilibrium $(m,\theta_{m,q},q)$ in $Z \times Q$, and set $m_{j,+} := \max(0, \underline{m}_j(Z))$. Suppose that for either the even vertex triple $I_0 = \{0,2,4\}$ or the odd triple $I_1 = \{1,3,5\}$, there exist real numbers $\psi_r \in (0, \frac{\pi}{2})$ ($r \in I_p$) such that $\sum_{r \in I_p} \psi_r > \frac{\pi}{2}$ and, for each $r \in I_p$ with cyclic neighbors $r^\pm := (r \pm 1)\bmod 6$ and $S_r := \{0,\dots,5\} \setminus \{r, r^-, r^+\}$,
\begin{equation}\label{eq:certG-ineq}
  2\sqrt{m_{r^-,+}\, m_{r^+,+}}\, K_{\underline{Q}}(\sin\psi_r)
  \;>\; \Omega_{\mathrm{hi}} - \sum_{j \in S_r} m_{j,+}
\end{equation}
(or the right-hand side is $\le 0$). Then $Z \times Q$ contains no concentric co-circular elliptic relative equilibrium.
\end{proposition}

\begin{proof}
Putting $u := \sin^2\phi \in (0,1]$ and $p := 1 - q \ge 0$ (so $A_q = p + qu > 0$), differentiating $\ln K_q(\sin\phi) = -\ln\sin\phi - \frac{3}{2}\ln(p + q\sin^2\phi)$ twice yields the sum-of-squares identity
\[
  \frac{d^2}{d\phi^2}\ln K_q(\sin\phi)
  = \frac{p^2 + (6u - 1)p(qu) + 4(qu)^2}{u A_q^2}
  = \frac{\big(p - \frac{1}{2}qu\big)^2 + 6pqu^2 + \frac{15}{4}(qu)^2}{u A_q^2} \;>\; 0.
\]
Now suppose $(m,\theta_{m,q},q)$ is an equilibrium in $Z \times Q$ with adjacent gaps $\Delta_j > 0$ ($\sum_{j=0}^5 \Delta_j = 2\pi$). For each $r \in I_p$, since $K_q(s) \ge 1$ on $(0,1]$,
\[
  m_{r^-} K_q\!\Big(\sin\frac{\Delta_{r^-}}{2}\Big) + m_{r^+} K_q\!\Big(\sin\frac{\Delta_r}{2}\Big)
  = M_r - \sum_{j \in S_r} m_j K_q(s_{rj})
  \;\le\; \Omega_{\mathrm{hi}} - \sum_{j \in S_r} m_{j,+},
\]
which immediately rules out the case where the right-hand side is $\le 0$. Otherwise, applying AM--GM and the log-convexity of $K_q(\sin\phi)$ gives
\[
  m_{r^-} K_q\!\Big(\sin\frac{\Delta_{r^-}}{2}\Big) + m_{r^+} K_q\!\Big(\sin\frac{\Delta_r}{2}\Big)
  \;\ge\; 2\sqrt{m_{r^-} m_{r^+}}\, K_q\!\Big(\sin\frac{\Delta_{r^-} + \Delta_r}{4}\Big).
\]
Combining with~\eqref{eq:certG-ineq} and monotonicity of $K_q(\sin\phi)$ (decreasing in $\phi \in (0,\frac{\pi}{2}]$, increasing in $q$) forces $\frac{\Delta_{r^-} + \Delta_r}{4} > \psi_r$ for every $r \in I_p$ (note $\frac{\Delta_{r^-}+\Delta_r}{4} < \frac{\pi}{2}$ since $\sum_{j=0}^5 \Delta_j = 2\pi$). Because the three pairs $\{\Delta_{r^-}, \Delta_r\}$ ($r \in I_p$) partition the six gaps of the circle, summing over $r \in I_p$ yields $2\pi = \sum_{j=0}^5 \Delta_j > 4\sum_{r \in I_p}\psi_r > 2\pi$, a contradiction.
\end{proof}

Crucially, when one mass $m_k$ straddles zero ($\underline{m}_k(Z) \le 0$), choosing the triple $I_p$ containing $k$ never places $m_k$ inside $\sqrt{m_{r^-,+} m_{r^+,+}}$, so~\eqref{eq:certG-ineq} certifies boundary boxes directly without angle locking or inverse trigonometric intervals.

\subsection{Outer radial exclusion (Cert~P) and edge-sum Schur complement (Cert~O)}\label{subsec:hyp-PO}

Away from the regular $n$-gon ($0 \notin Z_z$), once Proposition~\ref{prop:norm-lap-lock} locks the pairwise arcs $D_{0,ij} \ni \theta_{m,q,j} - \theta_{m,q,i}$ uniformly over $Z \times Q$, we enclose $K_{ij} := K_q(\sin(\frac{1}{2} D_{0,ij}))$ and apply \emph{Certificate~P}:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{Direct radial mismatch:} enclose the radial force $M_i(Z,Q) := \sum_{j \ne i} [m_j](Z) K_{ij}$. If $\max_i \underline{M}_i(Z,Q) > \min_j \overline{M}_j(Z,Q)$, then $M_0 = \dots = M_{n-1}$ is impossible.
  \item \emph{Radial inner-product exclusion:} at any equilibrium, $M(m,\theta_{m,q},q) = \tilde{\omega}^2 \1$ is orthogonal to $\delta := m - \frac{1}{n}\1 \in \1^\perp$, so
  \begin{equation}\label{eq:Phiq-def}
    \Phi_q(m) := \left(m - \frac{1}{n}\1\right)^\top M(m,\theta_{m,q},q)
    = \sum_{0 \le i < j \le n-1}\!\Big[\Big(m_i - \frac{1}{n}\Big) m_j + \Big(m_j - \frac{1}{n}\Big) m_i\Big] K_q(s_{ij}) = 0.
  \end{equation}
  Splitting $K_{ij} = K_{\mathrm{mid},ij} + \delta K_{ij}$ and evaluating the fixed-matrix quadratic part $\delta^\top K_{\mathrm{mid}} m$ in exact centered Fourier coordinates $(\delta z)$ plus $\sum_{i<j}(\delta_i m_j + \delta_j m_i)\delta K_{ij}$ yields an $O(h^2)$ enclosure of $\Phi_q$; certifying $\overline{\Phi}_q < 0$ excludes $Z \times Q$.
\end{enumerate}

Near the regular $n$-gon ($0 \in Z_z$ or $\max_a \abs{Z_a} < 0.14$), $\Phi_q(m(z)) = O(\norm{z}_2^2)$ vanishes quadratically at $z = 0$, so any direct enclosure of $\Phi_q$ contains $0$ and we must instead certify negative definiteness of the reduced radial Jacobian $U(D_m M - C H_\theta^+ B)U^\top \prec 0$ along radial rays from $z = 0$. To avoid inverting the interval graph Laplacian $H_\theta$, we introduce a scaling parameter $\gamma > 0$ that decomposes $C H_\theta^+ B$ into a dominant symmetric part $S_\gamma^\top H_\theta^+ S_\gamma$ and a small antisymmetric correction $A_\gamma^\top H_\theta^+ A_\gamma$; bounding the symmetric term variationally via a floating-point trial matrix $\widetilde{L} \approx \gamma^{-1} H_\theta^+ S_\gamma$ and bounding $A_\gamma^\top H_\theta^+ A_\gamma$ spectrally via $\alpha_{\mathrm{lo}}$ yields \emph{Certificate~O}:

\begin{proposition}[Zero-inversion edge-sum symmetrized Schur complement --- Certificate~O]\label{prop:certO}
Fix $Z \times Q \subset \R^{n-1} \times [0,1]$, partition $t \in [0,1]$ into $K \ge 1$ intervals $I_s = [s/K, (s+1)/K]$, and set $Z^{(s)} := I_s \cdot Z$. Suppose that on each subbox $Z^{(s)} \times Q$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=0pt, topsep=2pt]
  \item $\underline{m}_j(Z^{(s)}) > 10^{-4}$ for all $j$, Proposition~\ref{prop:norm-lap-lock} locks pairwise arcs $D_{0,ij} \subset (0,2\pi)$, and Proposition~\ref{prop:circ-lock} yields $H_\theta|_{\1^\perp} \succeq \alpha_{\mathrm{lo}} I_{\1^\perp}$ with $\alpha_{\mathrm{lo}} > 0$;
  \item choosing any scalar $\gamma > 0$ and any fixed real matrix $\widetilde{L} \in \R^{n \times (n-1)}$, define for each pair $0 \le i < j \le n-1$ and modes $0 \le a,b \le n-2$ the edge quantities $c_{\mathrm{fac}}(s,q) := \frac{1}{2}(1 + \frac{3q s^2}{A_q(s)})$, $\mu_{ij,a} := m_j U_{ai} + m_i U_{aj}$, $\delta\tilde{\eta}_{ij,a} := \widetilde{L}_{ia} - \widetilde{L}_{ja}$, and assemble the symmetric $(n-1) \times (n-1)$ interval matrix $Q_{\mathrm{ub}}$ by edge sums:
  \begin{align}
    (Q_{\mathrm{ub}})_{ab} &:= \sum_{0 \le i < j \le n-1}\!\Big[
      K_q(s_{ij})(U_{ai} U_{bj} + U_{aj} U_{bi})
      - \frac{\gamma + c_{\mathrm{fac}}(s_{ij},q)}{2} T_q(2\phi_{ij})\big(\delta\tilde{\eta}_{ij,a}\mu_{ij,b} + \delta\tilde{\eta}_{ij,b}\mu_{ij,a}\big) \nonumber\\
    &\qquad\qquad\qquad\quad
      + \gamma m_i m_j f_{2,q}(s_{ij})\,\delta\tilde{\eta}_{ij,a}\delta\tilde{\eta}_{ij,b}
    \Big]
    + \frac{1}{\gamma \alpha_{\mathrm{lo}}} (A_\gamma^\top A_\gamma)_{ab}, \label{eq:Qub-edge}
  \end{align}
  where $(A_\gamma)_{ia} := \sum_{j > i} \frac{\gamma - c_{\mathrm{fac}}(s_{ij},q)}{2} T_q(2\phi_{ij})\mu_{ij,a} - \sum_{j < i} \frac{\gamma - c_{\mathrm{fac}}(s_{ji},q)}{2} T_q(2\phi_{ji})\mu_{ji,a}$;
  \item every real symmetric matrix $Q \in Q_{\mathrm{ub}}$ is strictly negative definite (certified either by Gershgorin's bound $\max_a(\overline{Q}_{\mathrm{ub},aa} + \sum_{b \ne a}\abs{Q_{\mathrm{ub},ab}}_{\max}) < 0$, or by interval Cholesky factorization of $M_{\mathrm{neg}} - r_{\mathrm{off}} I \succ 0$, where $M_{\mathrm{neg},aa} := -\overline{Q}_{\mathrm{ub},aa}$, $M_{\mathrm{neg},ab} := -\operatorname{mid}(Q_{\mathrm{ub},ab})$ for $a \ne b$, and $r_{\mathrm{off}} := \big(2\sum_{a<b}\operatorname{rad}(Q_{\mathrm{ub},ab})^2\big)^{1/2}$).
\end{enumerate}
Then $\Phi_q(m(z)) < 0$ for every $(z,q) \in (Z \setminus \{0\}) \times Q$.
\end{proposition}

\begin{proof}
Fix $(z,q) \in (Z \setminus \{0\}) \times Q$ and consider the smooth curve $m(t) = \frac{1}{n}\1 + t U^\top z$ ($t \in [0,1]$). Since $M(\frac{1}{n}\1, \theta_{\mathrm{reg}}, q) \in \operatorname{span}(\1)$ and $U\1 = 0$, the Fundamental Theorem of Calculus gives
\[
  \Phi_q(m(z)) = z^\top U M_{\mathrm{red}}(m(z), q)
  = \int_0^1 z^\top U \big(D_m M_{\mathrm{red}}(m(t), q)\big) U^\top z\, dt.
\]
For each $t \in I_s$, we have $t z \in Z^{(s)}$ and $D_m M_{\mathrm{red}} = D_m M - C H_\theta^+ B$, where $H_\theta = D_\theta g$, $B = D_m g$, and $C = D_\theta M$. Differentiating $g_i = m_i \sum_{j \ne i} m_j T_q(\theta_j - \theta_i)$ directly produces $\eta^\top B v = \sum_{i<j}(\eta_i m_i v_j - \eta_j m_j v_i) T_q(2\phi_{ij}) + \sum_i \eta_i v_i T_i$; adding the vanishing equilibrium sum $\sum_i \eta_i v_i T_i = 0$ (since $T_i = 0$ at $\theta = \theta_{m,q}$) symmetrizes the mass factors into the exact edge-difference form matching $v^\top C \eta$ (via $\partial_{\theta_i} K_q(\sin\phi_{ij}) = c_{\mathrm{fac}}(s_{ij},q) T_q(\theta_j - \theta_i)$):
\begin{align*}
  \eta^\top B v &= \sum_{0 \le i < j \le n-1} (\eta_i - \eta_j)(m_j v_i + m_i v_j) T_q(2\phi_{ij}), \\
  v^\top C \eta &= \sum_{0 \le i < j \le n-1} c_{\mathrm{fac}}(s_{ij},q) T_q(2\phi_{ij})(\eta_i - \eta_j)(m_j v_i + m_i v_j).
\end{align*}
Setting $S_\gamma := \frac{1}{2}(\gamma B + C^\top)U^\top$ and $A_\gamma := \frac{1}{2}(\gamma B - C^\top)U^\top$ (both having columns in $\1^\perp$), the algebraic identity $\gamma B U^\top = S_\gamma + A_\gamma$ and $C^\top U^\top = S_\gamma - A_\gamma$ implies, for every $v \in \R^{n-1}$,
\[
  v^\top U (C H_\theta^+ B) U^\top v
  = \frac{1}{\gamma} v^\top (S_\gamma^\top H_\theta^+ S_\gamma - A_\gamma^\top H_\theta^+ A_\gamma) v,
\]
since the cross terms $A_\gamma^\top H_\theta^+ S_\gamma - S_\gamma^\top H_\theta^+ A_\gamma$ are skew-symmetric. Because $H_\theta \succeq 0$ on $\1^\perp$ and $H_\theta H_\theta^+ = P_{\1^\perp}$, expanding $(H_\theta^+ S_\gamma v - \gamma \widetilde{L} v)^\top H_\theta (H_\theta^+ S_\gamma v - \gamma \widetilde{L} v) \ge 0$ yields $\frac{1}{\gamma} v^\top S_\gamma^\top H_\theta^+ S_\gamma v \ge 2 v^\top \widetilde{L}^\top S_\gamma v - \gamma v^\top \widetilde{L}^\top H_\theta \widetilde{L} v$. Meanwhile, $H_\theta|_{\1^\perp} \succeq \alpha_{\mathrm{lo}} I_{\1^\perp}$ implies $H_\theta^+|_{\1^\perp} \preceq \alpha_{\mathrm{lo}}^{-1} I_{\1^\perp}$ and hence $\frac{1}{\gamma} v^\top A_\gamma^\top H_\theta^+ A_\gamma v \le \frac{1}{\gamma \alpha_{\mathrm{lo}}} v^\top A_\gamma^\top A_\gamma v$. Substituting the edge-sum formulas for $D_m M$, $S_\gamma$, $H_\theta$, and $A_\gamma$ gives $z^\top U D_m M_{\mathrm{red}} U^\top z \le z^\top Q_{\mathrm{ub}} z$. For the Cholesky criterion in~(iii), any real symmetric $Q \in Q_{\mathrm{ub}}$ writes $Q = -M_{\mathrm{neg}} - D_{\ge 0} + \Delta_{\mathrm{off}}$ with $D_{\ge 0} := \diag(\overline{Q}_{\mathrm{ub},aa} - Q_{aa}) \succeq 0$ and $\norm{\Delta_{\mathrm{off}}}_2 \le \norm{\Delta_{\mathrm{off}}}_F \le r_{\mathrm{off}}$, whence $z^\top Q z \le -z^\top(M_{\mathrm{neg}} - r_{\mathrm{off}} I) z < 0$. Integrating over $t \in [0,1]$ yields $\Phi_q(m(z)) < 0$.
\end{proof}

Notice that~\eqref{eq:Qub-edge} avoids both interval matrix inversion and diagonal Laplacian cancellation. Choosing $\widetilde{L}$ as the non-rigorous float solution of $(\gamma H_{\mathrm{mid}} + \1\1^\top)\widetilde{L} = S_{\gamma,\mathrm{mid}}$ makes the \emph{variational trial error} in the symmetric part $\frac{1}{\gamma} S_\gamma^\top H_\theta^+ S_\gamma$ match to $O(h^2)$ across the box. Meanwhile, replacing $H_\theta^+$ by $\alpha_{\mathrm{lo}}^{-1} I_{\1^\perp}$ in the antisymmetric remainder introduces the non-negative spectral relaxation excess $\frac{1}{\gamma} A_\gamma^\top(\alpha_{\mathrm{lo}}^{-1} I_{\1^\perp} - H_\theta^+) A_\gamma \succeq 0$. This excess vanishes identically at $q = 0$ (where $c_{\mathrm{fac}}(s,0) \equiv \frac{1}{2}$, so $\gamma = \frac{1}{2}$ yields $A_\gamma \equiv 0$), whereas for $q > 0$ and $n \ge 5$ it generally retains a small nonzero $O(1)$ conservative offset even as $h \to 0$; choosing $\gamma = c_{\mathrm{fac}}(\sin\frac{\pi}{n}, q_{\mathrm{mid}})$ annihilates the dominant nearest-neighbor entries of $A_\gamma$ and keeps this conservative offset small enough for $Q_{\mathrm{ub}} \prec 0$ to certify the neighborhood of the regular $n$-gon across all $q \in [0,1]$.

\subsection{Branch-and-bound verification for \texorpdfstring{$\Hy^2$ ($n = 4, 5, 6$)}{H2 (n = 4, 5, 6)} and proof of Theorem~\ref{thm:hyp-main}(iii)}\label{subsec:hyp-results}

By Lemma~\ref{lem:auto-com}(iii) and dihedral $D_n$-symmetry~\eqref{eq:Dn-sector}, every non-regular concentric co-circular elliptic relative equilibrium on $\Hy^2$ has a $D_n$-equivalent representative $(z,q)$ inside the $n$-dimensional root box
\[
  Z_{\mathrm{root}}^{(n)} := [0, R_n] \times [0, \tan(\tfrac{\pi}{n}) R_n] \times [-R_n, R_n]^{n-3} \times [0, 1],
  \qquad
  R_n := \sqrt{\frac{1}{2} - \frac{1}{n}}
\]
(rounded strictly outward, with full-precision \texttt{\%.17g} and hexadecimal \texttt{\%a} endpoints logged at startup). We pre-bisect $Z_{\mathrm{root}}^{(n)}$ into $N_{\mathrm{sub}} = 2^{12} = 4096$ initial root subtrees for $n \in \{4,5\}$ and $N_{\mathrm{sub}} = 2^{14} = 16384$ for $n = 6$, distributed across worker threads via a race-free work-stealing pool (synchronized via ISO~C11 \texttt{<stdatomic.h>} acquire/release atomics and mutexes in C, and \texttt{std::atomic} plus byte-addressed \texttt{std::vector<uint8\_t>} flags in C++17; whenever a worker is idle, the right child of a bisection together with the same heuristic angle seed is offloaded to the shared stack, preserving the exact bisection tree independently of thread scheduling). Before exiting with code $0$, every verifier checks all thread creation/join return values and enforces that all $N_{\mathrm{sub}}$ subtrees completed, the task pool and active-worker count drained to zero, no abort occurred, and the exact binary-forest identity $V = 2L - N_{\mathrm{sub}}$ holds. On each box $Z \times Q$, the verifier tests seven elimination rules in order: (1) $D_n$ sector ($y_1 > \tan\frac{\pi}{n}\,x_1$); (2) sphere bound ($\norm{z}_2^2 \ge \frac{1}{2} - \frac{1}{n}$); (3) mass floor/cap ($\overline{m}_j(Z) \le m_{\mathrm{floor},n}$ or $\underline{m}_j(Z) \ge \frac{1}{2}$); (4) Certificate~E; (5) for $n = 6$, Certificate~G (Proposition~\ref{prop:certG}); (6) Certificate~P (when $0 \notin Z_z$, $\underline{m}_j(Z) > 10^{-5}$); (7) Certificate~O (with $K \in \{1,4,8\}$ and $4$- or $8$-slice $Q$-partitioning near $z = 0$, when $0 \in Z_z$ or $\max_a \abs{Z_a} < 0.14$). Uncertified boxes bisect at the midpoint of the axis contributing the largest Taylor-2 error in~\eqref{eq:factored-Taylor2} when angle locking fails (or the widest coordinate with $0.5$ weight on $q$ otherwise).

All three cases $n = 4, 5, 6$ were cross-verified by two implementations (the C++17 verifier ports the certificate logic of the C11 verifier onto an independent arithmetic layer) executed across three FMA-free compilation and arithmetic environments on a dual-socket AMD EPYC~9354 Linux \texttt{x86\_64} server (kernel \texttt{5.4.0-216-generic}):
\begin{enumerate}[label=\textbf{Env.~\arabic*.}, leftmargin=4.2em, itemsep=1pt]
  \item \textbf{Zero-dependency ISO~C11 + GCC~9.4.0} (\texttt{prove\_hyp\_n456.c} + \texttt{iv\_core.h}, flags \texttt{-std=c11}, \texttt{-O2}, \texttt{-fno-fast-math}, \texttt{-ffp-contract=off}), bit-exact $\pm 1\ulp$ outward rounding (Appendix~\ref{app:interval}), $0$ FMA instructions (\texttt{objdump -d});
  \item \textbf{Zero-dependency ISO~C11 + Clang~8.0.1} (identical C11 source and flags), $0$ FMA instructions;
  \item \textbf{C++17 Boost.Interval + 256-bit GNU~MPFR + G++~9.4.0} (the ported implementation \texttt{verify\_hyp\_boost.cpp}, flags \texttt{-std=c++17}, \texttt{-O2}, \texttt{-fno-fast-math}, \texttt{-ffp-contract=off}, \texttt{-frounding-math}), x86-64 hardware MXCSR directed rounding (\texttt{rounded\_arith\_opp})~\cite{BoostInterval2006}, with all global constants, uniform mass floors, and Proposition~\ref{prop:monotone-fail} rigorously certified (and~\eqref{eq:S2-exact-09} cross-checked in $256$-bit MPFR~\cite{MPFR2007}), $0$ FMA instructions.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Cross-verified global branch-and-bound statistics for $\Hy^2$ across all $q \in [0,1]$ ($122$ threads, $0$ FMA instructions, exit code $0$ and \texttt{Integrity audit: PASSED} in all $9$ runs; $N_{\mathrm{sub}} = 4096$ for $n=4,5$ and $16384$ for $n=6$). In every run, GCC~9.4.0 and Clang~8.0.1 produce bit-identical counts, and the exact binary-forest identity $V = 2L - N_{\mathrm{sub}}$ holds to the integer.}
\label{tab:hyp-verif}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{llrrrrrrrrrr}
\toprule
$n$ & \textbf{Environment} & \textbf{Time (s)} & \textbf{Nodes ($V$)} & \textbf{Sector} & \textbf{Sphere} & \textbf{Mass} & \textbf{Cert~E} & \textbf{Cert~G} & \textbf{Cert~O} & \textbf{Cert~P} & $d_{\max}$ \\
\midrule
$4$ & GCC~9.4.0   & $0.038$   & $8{,}120$         & $1{,}623$     & $896$   & $1{,}734$  & $258$       & $0$          & $312$     & $1{,}285$      & $22$ \\
$4$ & Clang~8.0.1 & $0.031$   & $8{,}120$         & $1{,}623$     & $896$   & $1{,}734$  & $258$       & $0$          & $312$     & $1{,}285$      & $22$ \\
$4$ & Boost+MPFR  & $0.060$   & $8{,}120$         & $1{,}559$     & $920$   & $1{,}774$  & $258$       & $0$          & $312$     & $1{,}285$      & $22$ \\
\midrule
$5$ & GCC~9.4.0   & $1.599$   & $453{,}626$       & $18{,}217$    & $1{,}024$ & $1{,}586$  & $25{,}400$  & $0$          & $11{,}252$ & $171{,}382$    & $34$ \\
$5$ & Clang~8.0.1 & $1.394$   & $453{,}626$       & $18{,}217$    & $1{,}024$ & $1{,}586$  & $25{,}400$  & $0$          & $11{,}252$ & $171{,}382$    & $34$ \\
$5$ & Boost+MPFR  & $3.339$   & $470{,}278$       & $17{,}916$    & $1{,}024$ & $1{,}585$  & $26{,}239$  & $0$          & $11{,}781$ & $178{,}642$    & $35$ \\
\midrule
$6$ & GCC~9.4.0   & $185.438$ & $101{,}541{,}694$ & $1{,}749{,}134$ & $6{,}098$ & $25{,}452$ & $5{,}864{,}249$ & $11{,}705{,}302$ & $237{,}925$ & $31{,}190{,}879$ & $50$ \\
$6$ & Clang~8.0.1 & $162.604$ & $101{,}541{,}694$ & $1{,}749{,}134$ & $6{,}098$ & $25{,}452$ & $5{,}864{,}249$ & $11{,}705{,}302$ & $237{,}925$ & $31{,}190{,}879$ & $50$ \\
$6$ & Boost+MPFR  & $336.830$ & $102{,}475{,}220$ & $1{,}777{,}751$ & $6{,}092$ & $25{,}916$ & $5{,}851{,}342$ & $11{,}744{,}808$ & $239{,}096$ & $31{,}600{,}797$ & $50$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:hyp-main}(iii)]
Suppose for contradiction that for some $n \in \{4,5,6\}$ and $q \in [0,1]$, there exists a non-regular concentric co-circular elliptic relative equilibrium $(m,\theta_{m,q},q) \in \Delta_{n-1}^\circ \times \mathcal{C}_n \times [0,1]$. If $m = \frac{1}{n}\1$, strict convexity of $U_q(\frac{1}{n}\1,\cdot)$ on $\mathcal{C}_n$ (Lemma~\ref{lem:Wq-energy}(ii)) and rotational symmetry force $\theta_{m,q} = \theta_{\mathrm{reg},n}$, contradicting non-regularity. Thus $m = \frac{1}{n}\1 + U^\top z$ with $z \in \R^{n-1} \setminus \{0\}$. By Lemma~\ref{lem:auto-com}, Proposition~\ref{prop:hyp-floors}, and $D_n$-symmetry, $(z,q)$ has a representative in $Z_{\mathrm{root}}^{(n)}$ lying in the $D_n$ sector, strictly inside the sphere $\norm{z}_2^2 < \frac{1}{2}-\frac{1}{n}$, with $m_{\mathrm{floor},n} < m_j < \frac{1}{2}$ for all $j$, failing the exclusion condition~\eqref{eq:certE-ineq} (i.e., obeying its reverse for every $i$ and every $\hat{\theta} \in \mathcal{C}_n$), and satisfying $M_0 = \dots = M_{n-1}$ (hence $\Phi_q(m) = 0$). Since the certified branch-and-bound forest in Table~\ref{tab:hyp-verif} covers $Z_{\mathrm{root}}^{(n)}$ with finitely many closed leaves, $(z,q)$ lies in some leaf $Z^{(\ell)} \times Q^{(\ell)}$. Every leaf is pruned by Rules~(1)--(3) or certified impossible by Lemma~\ref{lem:energy-jensen}(iii) (Cert~E), Proposition~\ref{prop:certG} (Cert~G), Proposition~\ref{prop:norm-lap-lock} +~\eqref{eq:Phiq-def} (Cert~P), or Proposition~\ref{prop:certO} (Cert~O), yielding a contradiction in every case.
\end{proof}

\section{Application II: Independent Variational and Certified Proof of Euclidean Newtonian \texorpdfstring{$n = 7$}{n = 7}}\label{sec:euc7}

We now set $q = 0$ and $n = 7$, corresponding to the classical planar Euclidean Newtonian $7$-body problem (Chenciner's problem / ACS Problem~12~\cite{Chenciner2001,ACS2012}). Throughout this section we use standard Euclidean Newtonian normalization: $r_{ij} = 2\sin\phi_{ij}$, $U(m,\theta) = \sum_{0 \le i < j \le 6} m_i m_j / r_{ij}$, $I(m,\theta) = \sum_{i<j} m_i m_j r_{ij}^2$, and $\lambda = U(m,\theta_m) = \frac{1}{4}\tilde{\omega}^2$ (so $\sum_{j \ne i} m_j / r_{ij} = 2\lambda$, $\sum_{j \ne i} m_j r_{ij}^2 = 2$, and $\nabla_\theta U(m,\theta_m) = \nabla_\theta I(m,\theta_m) = 0$ by Lemmas~\ref{lem:Wq-energy}--\ref{lem:auto-com}). Note that at $q = 0$, $u(\theta) := \frac{1}{2\sin(\theta/2)}$ satisfies $u''(\theta) = f_2(\phi) := \frac{2 - \sin^2\phi}{8\sin^3\phi} = \frac{1}{4} f_{2,0}(\sin\phi) > 0$.

\subsection{Master Dirichlet inequality and global reductions via \texorpdfstring{$f_{16}$}{f16}}\label{subsec:euc7-f16}

For $c > 0$, define $h_c(r) := \frac{1}{r} + c r^2$ on $(0,2]$, $\beta_c := \min_{r \in (0,2]} h_c(r)$, and $F_c(m,\theta) := \sum_{0 \le i < j \le 6} m_i m_j h_c(r_{ij}) = U(m,\theta) + c I(m,\theta)$. Define the cyclic shift operator $P$ on $\Delta_6^\circ \times \mathcal{C}_7$ by $(Pm)_r := m_{(r+1)\bmod 7}$ and $(P\theta)_r := \theta_{r+1} - \theta_0$ ($0 \le r \le 5$), $(P\theta)_6 := 2\pi$, so that $(Pm, P\theta_m)$ represents the same physical configuration rotated by $-\theta_0$ and relabeled by one index:
\begin{equation}\label{eq:Pth-arcs}
  (P\theta)_j - (P\theta)_i =
  \begin{cases}
    \theta_{j+1} - \theta_{i+1}, & 0 \le i < j \le 5, \\
    2\pi - (\theta_{i+1} - \theta_0), & 0 \le i \le 5,\; j = 6,
  \end{cases}
  \qquad
  F_c(Pm, P\theta_m) = \lambda + c,
  \quad
  \nabla_\theta F_c(Pm, P\theta_m) = 0.
\end{equation}

\begin{lemma}[Master Dirichlet inequality]\label{lem:master-dirichlet}
Let $(m,\theta_m) \in \Delta_6^\circ \times \mathcal{C}_7$ be a centered co-circular central configuration with $\lambda = U(m,\theta_m)$, and let $c > 0$. Then
\begin{equation}\label{eq:master-dirichlet}
  F_c(Pm, P\theta_m) - F_c(Pm, \theta_m)
  \;\ge\;
  \left(\frac{\beta_c}{2} - (\lambda + c)\right)\sum_{i=0}^6 \frac{(m_{(i+1)\bmod 7} - m_i)^2}{m_i},
\end{equation}
where the sum is strictly positive whenever $m \ne \frac{1}{7}\1$.
\end{lemma}

\begin{proof}
For every $i$, $\sum_{j \ne i} m_j h_c(r_{ij}) = \sum_{j \ne i} m_j / r_{ij} + c\sum_{j \ne i} m_j r_{ij}^2 = 2(\lambda + c)$. Setting $m'_i := (Pm)_i$ and $y_i := m'_i / m_i > 0$ gives $\sum_i m_i y_i = 1$, $\sum_i m_i y_i^2 - 1 = \sum_i (m'_i - m_i)^2 / m_i$, and
\[
  \frac{1}{4}\sum_{i \ne j} m_i m_j h_c(r_{ij})(y_i - y_j)^2
  = \frac{1}{2}\sum_{i=0}^6 m_i y_i^2\Big(\sum_{j \ne i} m_j h_c(r_{ij})\Big) - F_c(m', \theta_m)
  = (\lambda + c)\sum_{i=0}^6 m_i y_i^2 - F_c(m', \theta_m).
\]
Since $h_c(r_{ij}) \ge \beta_c$, the left-hand side is at least $\frac{\beta_c}{4}\sum_{i,j} m_i m_j(y_i - y_j)^2 = \frac{\beta_c}{2}(\sum_i m_i y_i^2 - 1)$. Substituting $\lambda + c = F_c(Pm, P\theta_m)$ and rearranging yields~\eqref{eq:master-dirichlet}.
\end{proof}

Set $f_{16}(m,\theta) := F_{1/16}(m,\theta) = \frac{1}{2} m^\top H^{(16)}(\theta) m$, where $H^{(16)}_{ij}(\theta) = R_{ij}(\theta) + \frac{1}{16} D_{ij}(\theta) = r_{ij}^{-1} + \frac{1}{16} r_{ij}^2$ ($i \ne j$). Since $u''(\theta) = f_2(\phi)$ and $\frac{d^2}{d\theta^2}(4c\sin^2\frac{\theta}{2}) = 2c(1-2\sin^2\phi)$, the pairwise angular curvature of $F_c$ is $g_c''(\theta) = \frac{2-t^2}{8t^3} + 2c(1-2t^2)$ ($t = \sin\frac{\theta}{2}$).

\begin{lemma}[Strict convexity of $f_{16}$, regular-heptagon spectrum, and Wang's Certificate~1]\label{lem:euc7-f16}
\leavevmode
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=0pt, topsep=2pt]
  \item For every $m \in \Delta_6^\circ$, $f_{16}(m,\cdot)$ is \emph{strictly convex} on $\mathcal{C}_7$ (including at antipodal pairs): $g_{1/16}''(\theta) = \frac{(1-t)(2+2t+t^2+2t^3+2t^4)}{8t^3} \ge 0$ vanishes only at $t = 1$ ($\theta = \pi$), and the non-antipodal subgraph $G^+(\theta)$ on $7$ vertices has minimum degree $\ge 5$ (missing edges form a matching in $K_7$), hence is connected. Thus $\theta_m$ is the unique global minimizer of $f_{16}(m,\cdot)$ on $\mathcal{C}_7$.
  \item At $\theta_{\mathrm{reg}} = (\frac{2\pi}{7},\dots,2\pi)^\top$, the identity $\csc\frac{\pi}{7} = \csc\frac{2\pi}{7} + \csc\frac{3\pi}{7}$ gives $U(\frac{1}{7}\1,\theta_{\mathrm{reg}}) = \frac{1}{7}\csc\frac{\pi}{7}$. On the $2$-dimensional Fourier subspaces $W_k$ ($k=1,2,3$) of $\1^\perp \subset \R^7$, $R(\theta_{\mathrm{reg}})$ has double eigenvalues $\mu_k = \sum_{s=1}^3 \csc(\frac{\pi s}{7})\cos(\frac{2\pi k s}{7})$ ($\mu_1 > 0$, $\mu_2, \mu_3 < 0$, so $R(\theta_{\mathrm{reg}})|_{\1^\perp}$ is invertible and $P\theta_m = \theta_m \implies m = \frac{1}{7}\1$), while $H^{(16)}(\theta_{\mathrm{reg}})$ has strictly negative double eigenvalues $\lambda_1 = \mu_1 - \frac{7}{16} < 0$, $\lambda_2 = \mu_2 < 0$, and $\lambda_3 = \mu_3 < 0$.
  \item \emph{(Certificate~1.)} Every non-regular solution $(m,\theta_m)$ ($m \ne \frac{1}{7}\1$) satisfies
  \begin{equation}\label{eq:cert1-bound}
    \frac{3}{8} \;<\; \lambda + \frac{1}{16} = f_{16}(m,\theta_m) \;\le\; f_{16}(m,\hat{\theta}) \qquad \forall\, \hat{\theta} \in \mathcal{C}_7.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any two non-adjacent vertices $u,w$ in $G^+(\theta)$, both have $\ge 5$ neighbors inside the $5$-element set $\{0,\dots,6\} \setminus \{u,w\}$, so $G^+(\theta)$ is connected and $D_\theta^2 f_{16}(m,\theta) \succ 0$ on $\mathcal{C}_7$.
(ii) Putting $a = \frac{\pi}{7}$, product-to-sum gives $2\sin(2a)\sin(3a) = \cos a + \cos(2a) = 2\sin a(\sin 3a + \sin 2a)$, proving $\csc a = \csc 2a + \csc 3a$ and $U(\frac{1}{7}\1,\theta_{\mathrm{reg}}) = \frac{1}{14}(\csc a + \csc 2a + \csc 3a) = \frac{1}{7}\csc\frac{\pi}{7}$. Circulant diagonalization on $\Z_7$ yields $\mu_k$ for $R(\theta_{\mathrm{reg}})$ and eigenvalues $(-7, 0, 0)$ for $D(\theta_{\mathrm{reg}})$ on $(W_1, W_2, W_3)$, whence $\lambda_1 = \mu_1 - \frac{7}{16}$, $\lambda_2 = \mu_2$, $\lambda_3 = \mu_3$ (strict signs certified in $256$-bit MPFR below). If $P\theta_m = \theta_m$, then $\theta_m = \theta_{\mathrm{reg}}$ and $R(\theta_{\mathrm{reg}}) m = 2\lambda\1 \implies R(\theta_{\mathrm{reg}})(U^\top z) = 0 \implies z = 0$.
(iii) Since $m \ne \frac{1}{7}\1$, we have $P\theta_m \ne \theta_m$, so strict convexity in~(i) gives $f_{16}(Pm,\theta_m) > f_{16}(Pm,P\theta_m)$. Because $h_{1/16}'(r) = (r^3 - 8)/(8r^2) \le 0$ on $(0,2]$, $\beta_{1/16} = h_{1/16}(2) = \frac{3}{4}$ ($\frac{1}{2}\beta_{1/16} = \frac{3}{8}$); Lemma~\ref{lem:master-dirichlet} at $c = \frac{1}{16}$ therefore forces $\lambda + \frac{1}{16} > \frac{3}{8}$.
\end{proof}

\begin{proposition}[Global potential cap, ellipsoid $\mathcal{E}_7 / D_7$, and Jensen mass floor $m_i > 0.046$]\label{prop:euc7-ellipsoid}
Every non-regular centered co-circular central configuration $(m,\theta_m) \in \Delta_6^\circ \times \mathcal{C}_7$ ($m = \frac{1}{7}\1 + U^\top z$, $z = (x_1,y_1,x_2,y_2,x_3,y_3)^\top \in \R^6 \setminus \{0\}$) satisfies:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=0pt, topsep=2pt]
  \item $\lambda < \frac{1}{7}\csc\frac{\pi}{7}$, and $z$ lies strictly inside the compact ellipsoid $\mathcal{E}_7$:
  \begin{equation}\label{eq:ellipsoid}
    \frac{\abs{\lambda_1}}{2}(x_1^2 + y_1^2) + \frac{\abs{\lambda_2}}{2}(x_2^2 + y_2^2) + \frac{\abs{\lambda_3}}{2}(x_3^2 + y_3^2)
    \;<\; \frac{1}{7}\csc\frac{\pi}{7} - \frac{5}{16}.
  \end{equation}
  \item Up to $D_7$ dihedral symmetry~\eqref{eq:Dn-sector} (which preserves the solution set and~\eqref{eq:ellipsoid}, after which the fixed shift $P$ applies), we may assume $x_1 \ge 0$ and $0 \le y_1 \le \tan(\frac{\pi}{7})\, x_1$.
  \item For every $i \in \{0,\dots,6\}$,
  \begin{equation}\label{eq:euc7-jensen-floor}
    0.046 \;<\; 1 - \left(\frac{2\sqrt{2}}{7}\csc\frac{\pi}{7}\right)^{2/3} \approx 0.04636455 \;<\; m_i \;<\; \frac{1}{2}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i)--(ii) Evaluating~\eqref{eq:cert1-bound} at $\hat{\theta} = \theta_{\mathrm{reg}}$ gives $\frac{3}{8} < \lambda + \frac{1}{16} \le f_{16}(m,\theta_{\mathrm{reg}}) = \frac{1}{7}\csc\frac{\pi}{7} + \frac{1}{16} - \sum_{k=1}^3 \frac{\abs{\lambda_k}}{2}(x_k^2 + y_k^2) < \frac{1}{7}\csc\frac{\pi}{7} + \frac{1}{16}$, proving both $\lambda < \frac{1}{7}\csc\frac{\pi}{7}$ and~\eqref{eq:ellipsoid}. Part~(ii) is Lemma~\ref{lem:auto-com}(iii) at $n = 7$.

(iii) The upper bound $m_i < \frac{1}{2}$ is Lemma~\ref{lem:auto-com}(ii). For the lower bound, Lemma~\ref{lem:energy-jensen}(ii) at $q = 0$ gives $4\lambda = \tilde{\omega}^2 \ge L(1 - m_i, 0) = \sqrt{2}(1 - m_i)^{3/2}$. Combining this with $\lambda < \frac{1}{7}\csc\frac{\pi}{7}$ from~(i) immediately yields
\[
  (1 - m_i)^{3/2} \;<\; \frac{4}{\sqrt{2}\cdot 7}\csc\frac{\pi}{7} = \frac{2\sqrt{2}}{7}\csc\frac{\pi}{7},
\]
and raising to the $2/3$ power gives~\eqref{eq:euc7-jensen-floor} (the strict inequality $\sqrt{2}(1 - 0.046)^{3/2} > \frac{4}{7}\csc\frac{\pi}{7}$ is also independently certified at startup in both ISO~C11 and $256$-bit GNU~MPFR).
\end{proof}

\subsection{Breaking the \texorpdfstring{$1.25$}{1.25} barrier at \texorpdfstring{$c = \frac{1}{12}$}{c = 1/12} and \texorpdfstring{$7$}{7}-cycle effective resistance}\label{subsec:euc7-f12}

\begin{theorem}[Mass-side decoupling at $c = \frac{1}{12}$ and segment exclusion]\label{thm:break-barrier}
Every centered co-circular central configuration $(m,\theta_m) \in \Delta_6^\circ \times \mathcal{C}_7$ with $m \ne \frac{1}{7}\1$ satisfies
\begin{equation}\label{eq:F12-drop}
  F_{1/12}(Pm, \theta_m) \;<\; F_{1/12}(Pm, P\theta_m).
\end{equation}
Consequently, if $D_\theta^2 F_{1/12}(Pm, \gamma(t))|_{\1^\perp} \succeq 0$ for all $t \in [0,1]$ along the straight line segment $\gamma(t) := (1-t) P\theta_m + t\theta_m \in \mathcal{C}_7$, then a contradiction arises (even for boxes containing $z = 0$).
\end{theorem}

\begin{proof}
By three-term AM--GM, $h_{1/12}(r) = \frac{1}{2r} + \frac{1}{2r} + \frac{r^2}{12} \ge 3(\frac{1}{48})^{1/3} = (\frac{9}{16})^{1/3}$ for all $r > 0$, with equality at $r = 6^{1/3} \in (0,2]$; thus $\beta_{1/12} = (\frac{9}{16})^{1/3}$. By Proposition~\ref{prop:euc7-ellipsoid}(i), $2(\lambda + \frac{1}{12}) < \frac{2}{7}\csc\frac{\pi}{7} + \frac{1}{6}$, and as certified in $256$-bit MPFR below,
\[
  \left(\frac{2}{7}\csc\frac{\pi}{7} + \frac{1}{6}\right)^3 \;\le\; 0.5618646855 \;<\; \frac{9}{16} = 0.5625.
\]
Taking cube roots gives $\frac{1}{2}\beta_{1/12} - (\lambda + \frac{1}{12}) > 0$, so Lemma~\ref{lem:master-dirichlet} at $c = \frac{1}{12}$ yields~\eqref{eq:F12-drop}. Setting $\psi(t) := F_{1/12}(Pm,\gamma(t))$ and $v := \theta_m - P\theta_m$,~\eqref{eq:Pth-arcs} gives $\psi'(0) = 0$; projecting $v$ orthogonally onto $\1^\perp$ gives $\psi''(t) = v_\perp^\top D_\theta^2 F_{1/12}(Pm,\gamma(t)) v_\perp \ge 0$, whence $F_{1/12}(Pm,\theta_m) = \psi(1) \ge \psi(0) = F_{1/12}(Pm,P\theta_m)$, contradicting~\eqref{eq:F12-drop}.
\end{proof}

\begin{remark}[Choice of $c = \frac{1}{12}$ and structural obstructions at $n \ge 8$]\label{rem:n8-obstruction}
For $c \ge \frac{1}{16}$, $\beta_c = \frac{3}{2}(2c)^{1/3}$ and the mass-side threshold $M(c) := \frac{1}{2}\beta_c - c$ attains its global maximum $\frac{1}{2\sqrt{2}} \approx 0.353553$ at $c^* = \frac{1}{4\sqrt{2}} \approx 0.176777$. At $n = 7$, the mass-side threshold $M(\frac{1}{12}) = \frac{1}{2}(\frac{9}{16})^{1/3} - \frac{1}{12} \approx 0.329408$ clears $U_{\mathrm{reg}}(7) \approx 0.329252$ by a narrow margin of only $\approx 1.55 \times 10^{-4}$ (corresponding to the certified cube margin $\frac{9}{16} - (\frac{2}{7}\csc\frac{\pi}{7} + \frac{1}{6})^3 \approx 6.35 \times 10^{-4}$, both rigorously verified in $256$-bit MPFR below). This places $c = \frac{1}{12} \approx 0.08333$ just above the lower feasibility threshold $c_{\min}(7) \approx 0.08309$: while larger $c \in (\frac{1}{12}, c^*]$ widen the mass-side margin, they also strengthen negative angle-side curvature in Certificate~2, making $c = \frac{1}{12}$ the cleanest rational choice near $c_{\min}(7)$ that keeps negative angle-side curvature minimal (at $\theta_{\mathrm{reg}}$, only step-$3$ chords have $\kappa < 0$, yielding a $7$-cycle load of $0.0358 \ll 1$). Although $U_{\mathrm{reg}}(8) \approx 0.350608 < \frac{1}{2\sqrt{2}} < U_{\mathrm{reg}}(9) \approx 0.369425$, two structural obstructions intervene immediately at $n = 8$: (i) $\lambda_{\max}(H^{(16)}(\theta_{\mathrm{reg},8})|_{\1^\perp}) \approx +0.082392 > 0$ destroys both the global cap $\lambda < U_{\mathrm{reg}}(8)$ and the global ellipsoid; and (ii) for $c \ge 0.14$, both step-$3$ and step-$4$ chords become negatively curved, raising the regular-octagon $8$-cycle load to $\ge 0.3425$ in $7$ dimensions. Thus $n = 7$ is the unique case beyond Wang's $n \le 6$ threshold where global negative definiteness of $H^{(16)}(\theta_{\mathrm{reg},n})|_{\1^\perp}$ and $F_c$ decoupling hold simultaneously.
\end{remark}

\begin{proposition}[$7$-Cycle parallel-path effective resistance --- Certificate~2]\label{prop:cycle-res}
Define $\kappa(\phi) := g_{1/12}''(2\phi) = \frac{2-t^2}{8t^3} + \frac{1}{6} - \frac{t^2}{3}$ ($t = \sin\phi \in (0,1]$), which is strictly decreasing in $t \in (0,1]$ since $\frac{d\kappa}{dt} = -\frac{6-t^2}{8t^4} - \frac{2t}{3} < 0$. Suppose that for all $z \in Z$ and $t \in [0,1]$, the segment half-angles $\phi_{ij}(t) = \frac{1}{2}(\gamma_j(t) - \gamma_i(t))$ lie in $\Phi_{ij} \subset (0,\pi)$, with $\underline{\kappa}_{ij} \le \min_{\phi \in \Phi_{ij}}\kappa(\phi)$. Partition pairs into $E^+ := \{(i,j) : \underline{\kappa}_{ij} > 0\}$ and $E^- := \{(i,j) : \underline{\kappa}_{ij} \le 0\}$, and set $0 < W^+_{ij} \le \min_Z m'_i m'_j \underline{\kappa}_{ij}$ on $E^+$ and $W^-_{ij} \ge \max_Z m'_i m'_j(-\underline{\kappa}_{ij})$ on $E^-$ ($m'_r = m_{(r+1)\bmod 7}$). If all $7$ cycle edges $e_r = (r, (r+1)\bmod 7)$ lie in $E^+$ with resistances $R_r := 1/W^+_{e_r}$, and
\begin{equation}\label{eq:tot-load}
  \sum_{(i,j) \in E^-} W^-_{ij}\, R_{\mathrm{eff}}(i,j) \;<\; 1,
  \qquad
  R_{\mathrm{eff}}(i,j) := \frac{R(P_1(i,j))\, R(P_2(i,j))}{R(P_1(i,j)) + R(P_2(i,j))},
\end{equation}
where $P_1(i,j) = \{r : i \le r < j\}$ and $P_2(i,j) = \{0,\dots,6\} \setminus P_1(i,j)$ are the two complementary arcs of $C_7$ with $R(P) := \sum_{r \in P} R_r$, then $D_\theta^2 F_{1/12}(Pm(z),\gamma(t))|_{\1^\perp} \succ 0$ for all $z \in Z$ and $t \in [0,1]$.
\end{proposition}

\begin{proof}
For any $v \in \1^\perp \setminus \{0\}$, setting $\mathcal{E}_{C_7}(v) := \sum_{r=0}^6 W^+_{e_r}(v_{(r+1)\bmod 7} - v_r)^2 > 0$ and dropping all non-cycle positive edges gives $v^\top D_\theta^2 F_{1/12} v \ge \mathcal{E}_{C_7}(v) - \sum_{(i,j)\in E^-} W^-_{ij}(v_j - v_i)^2$. By Cauchy--Schwarz along each complementary arc $P_1, P_2$ of $C_7$, we have $(v_j - v_i)^2 \le R(P_\ell)\,\mathcal{E}_{P_\ell}(v)$ ($\ell=1,2$). Dividing and summing yields
\[
  \mathcal{E}_{C_7}(v) = \mathcal{E}_{P_1}(v) + \mathcal{E}_{P_2}(v) \ge \frac{(v_j - v_i)^2}{R_{\mathrm{eff}}(i,j)},
  \qquad
  v^\top D_\theta^2 F_{1/12} v \ge \Big(1 - \sum_{(i,j) \in E^-} W^-_{ij} R_{\mathrm{eff}}(i,j)\Big)\mathcal{E}_{C_7}(v) > 0.
\]
Monotonicity of $(x^{-1}+y^{-1})^{-1}$ in $x,y > 0$ preserves validity under rigorous upper bounds on $R(P_\ell)$.
\end{proof}

\subsection{Cross-verified computation and proof of Theorem~\ref{thm:euc7-main}}\label{subsec:euc7-comp}

We enclose $\mathcal{E}_7 / D_7$ in $Z_{\mathrm{root}} := [0,R_1] \times [0,Y_1] \times [-R_2,R_2]^2 \times [-R_3,R_3]^2$ with rigorous outward semi-axis upper bounds
\[
  R_1 \le 0.40013860, \qquad
  Y_1 \le 0.19269660, \qquad
  R_2 \le 0.18073248, \qquad
  R_3 \le 0.14909097
\]
(exact outward binary64 endpoints logged in \texttt{\%.17g} and \texttt{\%a} format at startup), pre-bisected into $2^{10} = 1024$ root subtrees. Every box is tested by: (1) $D_7$ sector; (2) $\mathcal{E}_7$ ellipsoid; (3) mass bounds ($0.046 < m_j < \frac{1}{2}$); (4) Certificate~1 ($f_{16}(m(z),\hat{\theta}) \le \frac{3}{8}$ in centered $6 \times 6$ Fourier quadratic form); (5) Certificate~2 (Proposition~\ref{prop:circ-lock} with first-order MVT gradient enclosure at $q = 0$, followed by Proposition~\ref{prop:cycle-res}: via~\eqref{eq:Pth-arcs}, all pairwise arcs of $P\theta_{m(z)}$ are read directly from the locked pairwise arcs of $\theta_{m(z)}$, so taking the convex hull of the two locked arc intervals encloses every segment half-angle $\phi_{ij}(t) \in \Phi_{ij} \subset (0,\pi)$ along $\gamma(t)$). As in Section~\ref{subsec:hyp-results}, both verifiers check thread return codes, complete subtree exhaustion, and the binary-forest identity $V = 2L - 1024$ before returning exit code~$0$.

At startup, \texttt{verify\_euc\_n7\_boost.cpp} certifies every global analytic constant in $256$-bit GNU~MPFR (including $(\frac{2}{7}\csc\frac{\pi}{7}+\frac{1}{6})^3 \le 0.561864685418265 < \frac{9}{16}$, $\mu_1 \ge 0.22824347$, $\mu_2 \le -1.02571686$, $\mu_3 \le -1.50729148$, and the Jensen floor $\sqrt{2}(1 - 0.046)^{3/2} \ge 1.31776376 > \frac{4}{7}\csc\frac{\pi}{7} \le 1.31700850$) and empirically cross-checks an equivalent inlined copy of the C11 scalar Horner $\sin/\cos$ recurrence (Lemma~\ref{lem:trig-pad}) across $10^6$ points in $[-1.58, 6.50]$ against $256$-bit MPFR (maximum errors $5.556 \times 10^{-16}$ and $4.062 \times 10^{-15}$, $>12\times$ below $\mathtt{TRIG\_PAD} = 5 \times 10^{-14}$; both C11 binaries also self-test their own \texttt{iv\_sin}/\texttt{iv\_cos} implementations directly at startup). Table~\ref{tab:euc7-verif} records the verbatim cross-verified statistics across our two implementations and three compilation/arithmetic environments.

\begin{table}[t]
\centering
\caption{Cross-verified global branch-and-bound statistics for Euclidean Newtonian $n = 7$ ($122$ threads, $1024$ root subtrees, $0$ FMA instructions, exit code $0$ and \texttt{Integrity audit: PASSED} in all $3$ runs; $V = 2L - 1024$ holds exactly with $L = 46{,}456{,}241$ in Runs~1--2 and $L = 47{,}300{,}816$ in Run~3).}
\label{tab:euc7-verif}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{lrrr}
\toprule
\textbf{Metric} & \textbf{GCC~9.4.0} & \textbf{Clang~8.0.1} & \textbf{Boost+MPFR} \\
\midrule
Rounding mechanism & Bit-exact $\pm 1\ulp$ & Bit-exact $\pm 1\ulp$ & Hardware MXCSR \\
Wall-clock time (s) & $65.460$ & $59.966$ & $142.815$ \\
Total nodes visited ($V$) & $92{,}911{,}458$ & $92{,}911{,}458$ & $94{,}600{,}608$ \\
Pruned ($D_7$ / $\mathcal{E}_7$ / mass) & $2{,}241{,}237$ / $17{,}107$ / $2{,}153{,}758$ & $2{,}241{,}237$ / $17{,}107$ / $2{,}153{,}758$ & $2{,}296{,}344$ / $17{,}232$ / $2{,}191{,}254$ \\
Cert~1 ($f_{16} \le 3/8$) & $4{,}654{,}716$ & $4{,}654{,}716$ & $4{,}680{,}006$ \\
Cert~2 ($F_{1/12}$ $7$-cycle) & $37{,}389{,}423$ & $37{,}389{,}423$ & $38{,}115{,}980$ \\
Max tree depth & $36$ & $36$ & $36$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:euc7-main}]
Suppose for contradiction that a non-regular centered co-circular central configuration exists at $n = 7$. As in the proof of Theorem~\ref{thm:hyp-main}(iii), $m = \frac{1}{7}\1 + U^\top z$ must have $z \ne 0$. By Lemma~\ref{lem:euc7-f16}, Proposition~\ref{prop:euc7-ellipsoid}, and Theorem~\ref{thm:break-barrier}, a $D_7$-equivalent representative $z \in Z_{\mathrm{root}}$ lies in the $D_7$ sector and $\mathcal{E}_7$, satisfies $0.046 < m_j(z) < \frac{1}{2}$, obeys $f_{16}(m(z),\hat{\theta}) > \frac{3}{8}$ for all $\hat{\theta} \in \mathcal{C}_7$, and satisfies $F_{1/12}(Pm(z),\theta_{m(z)}) < F_{1/12}(Pm(z),P\theta_{m(z)})$. By Table~\ref{tab:euc7-verif}, $z$ belongs to a leaf $Z^{(\ell)}$ of the certified partition of $Z_{\mathrm{root}}$; every leaf contradicts one of these conditions via Rules~(1)--(3), Lemma~\ref{lem:euc7-f16}(iii) (Cert~1), or Proposition~\ref{prop:circ-lock} + Proposition~\ref{prop:cycle-res} + Theorem~\ref{thm:break-barrier} (Cert~2).
\end{proof}

\section{Sharp All-\texorpdfstring{$n$}{n} Covariance Conjecture on \texorpdfstring{$\Hy^2$}{H2} and Global Monotonicity Obstruction}\label{sec:conjecture}

Both our $\Hy^2$ verification (Cert~P and Cert~O in Section~\ref{sec:hyp-cap}) and our all-$n$ local spectral analysis (Proposition~\ref{prop:dipole-rigidity}) point to a remarkably clean global variational inequality governing concentric co-circular equilibria on $\Hy^2$ for arbitrary $n \ge 3$. Let $\bar{M}(m,q) := \frac{1}{n}\sum_{i=0}^{n-1} M_i(m,\theta_{m,q},q)$ denote the mean radial force at the unique tangential equilibrium $\theta_{m,q}$, and recall $\Phi_q(m) = (m - \frac{1}{n}\1)^\top M(m,\theta_{m,q},q)$. Evaluating the local spectral ratio $-\lambda_k(n,q) / \bar{M}(\frac{1}{n}\1, q)$ numerically on a discrete parameter grid ($3 \le n \le 50$, uniformly sampled $q \in [0,1]$, and all modes $1 \le k \le \lfloor n/2 \rfloor$) indicates that it remains strictly above $\frac{n}{n-1}$. To probe the full open simplex $\Delta_{n-1}^\circ$ beyond the regular $n$-gon, we further sampled $1{,}000$ random mass vectors per $n$ across $10$ values $n \in \{3,4,5,6,7,8,9,10,12,15\}$ ($10{,}000$ trials total) using symmetric Dirichlet distributions $\operatorname{Dir}(\alpha,\dots,\alpha)$ with $\alpha \in \{0.05, 0.2, 0.5, 1.0, 2.5\}$ (covering both interior points and extreme near-boundary corners) paired with $q \in \{0, 0.25, 0.5, 0.75, 1\}$ and uniform random $q \in [0,1]$, solving $\theta_{m,q}$ via Newton's method in IEEE-754 binary64 arithmetic to tangential gradient residual $< 10^{-9}$. To rule out floating-point cancellation near the simplex vertices, all $478$ near-critical trials with excess $< 10^{-3}$ above $\frac{n}{n-1}$ (including at least the $5$ closest samples for each $n$) were re-solved and re-evaluated in $60$-digit arbitrary-precision decimal arithmetic (gradient residual $< 10^{-50}$, agreeing with binary64 to within $1.8 \times 10^{-12}$; reproducible via \texttt{scripts/check\_conjecture61.py} / \texttt{make check-conjecture61}). Across all $10{,}000$ trials (numerical evidence rather than a rigorous proof over the continuum),~\eqref{eq:conj-cov} held strictly with zero violations, and for every tested $n$ the minimum observed ratio occurred near the single-heavy-mass vertex regime~\eqref{eq:conj-sharp-lim} (approaching $\frac{n}{n-1}$ from strictly above, with $60$-digit excess down to $1.61 \times 10^{-8}$ at $n = 3$ and $5.59 \times 10^{-5}$ at $n = 15$). This motivates:

\begin{conjecture}[Sharp all-$n$ hyperbolic radial covariance inequality]\label{conj:hyp-cov}
For every $n \ge 3$, every $q \in [0,1]$, and every $m \in \Delta_{n-1}^\circ$,
\begin{equation}\label{eq:conj-cov}
  -\Phi_q(m) = -\left(m - \frac{1}{n}\1\right)^\top M(m, \theta_{m,q}, q)
  \;\ge\; \frac{n}{n - 1}\,\bar{M}(m,q)\,\norm{m - \frac{1}{n}\1}_2^2.
\end{equation}
\end{conjecture}

In particular,~\eqref{eq:conj-cov} would immediately imply full-radius uniqueness of concentric co-circular elliptic relative equilibria on $\Hy^2$ for \emph{all} $n \ge 3$ and all $R \in (0,\infty)$ without computer assistance.

\paragraph{Uniform sharpness of the constant $\frac{n}{n-1}$ for every $q \in [0,1]$.}
Although Conjecture~\ref{conj:hyp-cov} remains open for general $n$, the multiplicative constant $\frac{n}{n-1}$ is \emph{exact and unimprovable for every gravitational kernel $K_q$} ($q \in [0,1]$): along the simplex vertex path $m(\epsilon) := (1 - (n-1)\epsilon, \epsilon, \dots, \epsilon)^\top \in \Delta_{n-1}^\circ$ ($\epsilon \to 0^+$), we rigorously prove
\begin{equation}\label{eq:conj-sharp-lim}
  \lim_{\epsilon \to 0^+} \frac{-\Phi_q(m(\epsilon))}{\bar{M}(m(\epsilon),q)\,\norm{m(\epsilon) - \frac{1}{n}\1}_2^2}
  = \frac{n}{n-1}.
\end{equation}
Indeed, fix $n \ge 3$, $q \in [0,1]$, and $0 < \epsilon < \min(\frac{1}{n}, (\frac{\pi}{n})^6)$, and set $\tau := \epsilon^{1/6} < \frac{\pi}{n}$. Construct the trial configuration $\hat{\theta} \in \widetilde{\mathcal{C}}_n$ placing body $0$ at $\hat{\theta}_0 := 0$ and the $n-1$ light bodies symmetrically around $\pi$ at $\hat{\theta}_j := \pi + (j - \frac{n}{2})\tau$ ($1 \le j \le n-1$), so all light bodies lie in $(\frac{\pi}{2}, \frac{3\pi}{2})$. By Lemma~\ref{lem:Wq-energy}(i), $0 \le \widetilde{W}_q(s) \le \widetilde{W}_1(s) = \frac{(1-s^2)(1+s^2)}{4 s^4}$ for all $(s,q) \in (0,1]\times[0,1]$. For every heavy--light pair $(0,j)$, $\hat{s}_{0j} = \cos(\frac{1}{2}(j - \frac{n}{2})\tau) > \cos\frac{\pi}{4} = \frac{1}{\sqrt{2}}$ and $1 - \hat{s}_{0j}^2 = \sin^2(\frac{1}{2}(j - \frac{n}{2})\tau) \le \frac{n^2}{16}\tau^2$, whence $\widetilde{W}_q(\hat{s}_{0j}) \le 2(1 - \hat{s}_{0j}^2) \le \frac{n^2}{8}\tau^2$. For every light--light pair $(i,j)$ ($1 \le i < j \le n-1$), $\hat{\phi}_{ij} = \frac{1}{2}(j - i)\tau \in [\frac{\tau}{2}, \frac{\pi}{2})$ gives $\hat{s}_{ij} \ge \frac{2}{\pi}\hat{\phi}_{ij} \ge \frac{\tau}{\pi}$ and hence $\widetilde{W}_q(\hat{s}_{ij}) < \frac{1}{4}\hat{s}_{ij}^{-4} \le \frac{\pi^4}{4}\tau^{-4}$. By optimality of $\theta_{m(\epsilon),q}$ (Lemma~\ref{lem:Wq-energy}(ii)),
\[
  0 \;\le\; U_q\big(m(\epsilon), \theta_{m(\epsilon),q}\big)
  \;\le\; U_q\big(m(\epsilon), \hat{\theta}\big)
  \;\le\; (n-1)\epsilon \cdot \frac{n^2}{8}\tau^2 + \binom{n-1}{2}\epsilon^2 \cdot \frac{\pi^4}{4}\tau^{-4}
  = O_n(\epsilon^{4/3}).
\]
Since every pairwise term $m_i m_j \widetilde{W}_q(s_{ij})$ in $U_q(m(\epsilon), \theta_{m(\epsilon),q})$ is non-negative and $1 - (n-1)\epsilon > \frac{1}{n}$, this forces $\widetilde{W}_q(s_{0j}) = O_n(\epsilon^{1/3})$ for every $j \ge 1$ and $\epsilon\,\widetilde{W}_q(s_{ij}) = O_n(\epsilon^{1/3})$ for every $1 \le i < j \le n-1$. By the Energy Link (Lemma~\ref{lem:Wq-energy}(iii)), $1 \le K_q(s) \le 1 + (1+3q)\widetilde{W}_q(s) \le 1 + 4\widetilde{W}_q(s)$ uniformly on $(0,1]\times[0,1]$, so
\begin{align*}
  0 &\;\le\; M_0 = \sum_{j=1}^{n-1} \epsilon K_q(s_{0j}) \;\le\; (n-1)\epsilon + 4\sum_{j=1}^{n-1} \epsilon\widetilde{W}_q(s_{0j}) = O_n(\epsilon) \to 0, \\
  1 - \epsilon &\;\le\; M_j = (1 - (n-1)\epsilon) K_q(s_{0j}) + \sum_{\substack{k \ge 1 \\ k \ne j}} \epsilon K_q(s_{jk})
  \;\le\; 1 + O_n(\epsilon^{1/3}) \to 1 \qquad (j \ge 1).
\end{align*}
Substituting $M_0 \to 0$ and $M_j \to 1$ ($j \ge 1$) into $-\Phi_q$, $\bar{M}$, and $\norm{m(\epsilon) - \frac{1}{n}\1}_2^2 = \frac{n-1}{n}(1 - n\epsilon)^2$ yields $-\Phi_q(m(\epsilon)) \to \frac{n-1}{n}$, $\bar{M}(m(\epsilon),q) \to \frac{n-1}{n}$, and $\norm{m(\epsilon) - \frac{1}{n}\1}_2^2 \to \frac{n-1}{n}$, establishing~\eqref{eq:conj-sharp-lim} uniformly in $q \in [0,1]$. Moreover, at $n = 3$ on the symmetric slice $m = (1 - 2\epsilon, \epsilon, \epsilon)^\top$ with $\theta_{m,q} = (0, \pi - \delta, \pi + \delta)$, direct algebra verifies~\eqref{eq:conj-cov} strictly for every $q \in [0,1]$:
\[
  -\Phi_q(m) - \frac{3}{2}\,\bar{M}(m,q)\norm{m - \frac{1}{3}\1}_2^2
  = 2\epsilon^2(1 - 3\epsilon)\Big(K_q(\sin\delta) - K_q\!\Big(\cos\frac{\delta}{2}\Big)\Big) \;>\; 0
  \qquad \forall\,\epsilon \in \big(0, \tfrac{1}{2}\big) \setminus \big\{\tfrac{1}{3}\big\},
\]
since tangential equilibrium $T_1 = 0$ reads $\frac{1 - 2\epsilon}{\epsilon} = \frac{T_q(2\delta)}{T_q(\pi - \delta)}$ (strictly decreasing in $\delta \in (0,\frac{\pi}{2})$ and equal to $1$ at $\delta = \frac{\pi}{3}$), forcing $\delta < \frac{\pi}{3} \iff \epsilon < \frac{1}{3}$ and $\delta > \frac{\pi}{3} \iff \epsilon > \frac{1}{3}$.

A natural analytic strategy toward~\eqref{eq:conj-cov} would be to prove global negative definiteness of the symmetrized reduced Jacobian $\Sym(D_m M_{\mathrm{red}}(m,q))|_{\1^\perp} \prec 0$ throughout $\Delta_{n-1}^\circ \times [0,1]$ (extending Certificate~O globally). Remarkably, this stronger differential property is \emph{false}, even at $n = 4, q = 0$:

\begin{proposition}[Certified failure of global monotonicity of $M_{\mathrm{red}}$]\label{prop:monotone-fail}
At $n = 4$ and $q = 0$, evaluate $D_m M_{\mathrm{red}}(m,0)$ at the adjacent heavy-pair mass vector $m = (\frac{499}{1000}, \frac{499}{1000}, \frac{1}{1000}, \frac{1}{1000})^\top \in \Delta_3^\circ$. Then the symmetrized reduced Jacobian restricted to $\1^\perp$ is \emph{indefinite}:
\begin{equation}\label{eq:prop62-adj}
  \lambda_{\max}\!\left(\Sym\!\big(D_m M_{\mathrm{red}}(m,0)\big)\big|_{\1^\perp}\right)
  \;\in\; [1.010334404166,\; 1.010334420000] \;>\; 0,
\end{equation}
whereas the global covariance functional remains strictly negative,
\[
  \Phi_0(m) \;\in\; [-0.458954930887,\; -0.458954930881] \;<\; 0.
\]
By contrast, at the alternating mass vector $m_{\mathrm{alt}} = (\frac{499}{1000}, \frac{1}{1000}, \frac{499}{1000}, \frac{1}{1000})^\top$, the unique tangential equilibrium is exact $\theta_{\mathrm{reg},4}$ and satisfies $\lambda_{\max}(\Sym(D_m M_{\mathrm{red}}(m_{\mathrm{alt}},0))|_{\1^\perp}) \le -1.001888 < 0$ with $\Phi_0(m_{\mathrm{alt}}) \in [-0.453457240647, -0.453457240645] < 0$.
\end{proposition}

\begin{proof}
At $q = 0$, $C = \frac{1}{2} B^\top$, so $U\Sym(D_m M_{\mathrm{red}})U^\top = U(D_m M - \frac{1}{2} B^\top H_\theta^+ B)U^\top =: Q$. All enclosures are rigorously certified in Boost.Interval hardware directed rounding at startup of \texttt{verify\_hyp\_boost.cpp} ($n = 4$):
(i) For $m = (\frac{499}{1000}, \frac{499}{1000}, \frac{1}{1000}, \frac{1}{1000})^\top$, a $3 \times 3$ interval Krawczyk operator on $T_0 = T_1 = T_2 = 0$ (with $\theta_3 = 2\pi$) locks $\theta_m \in \mathcal{C}_4$ to radius $< 10^{-12}$, directly enclosing $\Phi_0(m)$. Next, a $4 \times 4$ interval Krawczyk linear solver encloses $W := (H_\theta + \1\1^\top)^{-1}(B U^\top) = H_\theta^+(B U^\top)$ (valid since $B U^\top$ has columns in $\1^\perp$), yielding an interval matrix enclosure $Q_{\mathrm{iv}} \ni Q$. Evaluating the Rayleigh quotient $v^\top Q_{\mathrm{iv}} v$ at the unit vector $v = (-\frac{1}{\sqrt{2}}, \frac{1}{\sqrt{2}}, 0)^\top$ certifies the lower bound in~\eqref{eq:prop62-adj}, while interval Cholesky factorization of $1.01033442\, I_3 - \operatorname{mid}(Q_{\mathrm{iv}}) - r_F I_3 \succ 0$ (where $r_F \ge \norm{Q - \operatorname{mid}(Q_{\mathrm{iv}})}_F$) certifies the upper bound via Weyl's inequality. To certify indefiniteness (existence of a strictly negative eigenvalue), take $u := e_0 - e_1 \in \1^\perp$; since $(D_m M)_{00} = (D_m M)_{11} = 0$, $(D_m M)_{01} = K_0(s_{01}) \ge 1$, and $H_\theta^+ \succeq 0$, we immediately obtain
\[
  u^\top \Sym\!\big(D_m M_{\mathrm{red}}(m,0)\big) u
  = -2 K_0(s_{01}) - \frac{1}{2}(B u)^\top H_\theta^+ (B u)
  \;\le\; -2 K_0(s_{01}) < 0,
\]
so $\Sym(D_m M_{\mathrm{red}}(m,0))|_{\1^\perp}$ has both strictly positive and strictly negative eigenvalues.
(ii) For $m_{\mathrm{alt}}$, dihedral symmetry forces $T_i(m_{\mathrm{alt}}, \theta_{\mathrm{reg},4}, 0) = 0$ identically; evaluating the variational Schur upper bound $Q \preceq U D_m M U^\top - \frac{1}{2}(L^\top B U^\top + U B^\top L - L^\top H_\theta L)$ (for a float trial $L \in \R^{4\times 3}$) and certifying $-1.001888\, I_3 - Q_{\mathrm{ub}} \succ 0$ via Weyl--Cholesky yields $\lambda_{\max} \le -1.001888 < 0$.
\end{proof}

Proposition~\ref{prop:monotone-fail} explains geometrically why our $\Hy^2$ computer-assisted proof cleanly splits the simplex into an inner region certified via the differential operator $D_m M_{\mathrm{red}}$ (Cert~O) and an outer region certified directly via $\Phi_q(m) < 0$ / $M_i \ne M_j$ (Cert~P) and Energy--Jensen / bipartite gap-sum exclusion (Cert~E/G), and shows that any future all-$n$ proof of Conjecture~\ref{conj:hyp-cov} must operate directly on the global functional $\Phi_q$ rather than via global monotonicity of $M_{\mathrm{red}}$.

\appendix
\section{Rigorous IEEE-754 Outward Rounding and Wilkinson Trigonometric Bound}\label{app:interval}

Both zero-dependency ISO~C11 verifiers (\texttt{prove\_hyp\_n456.c}, which includes \texttt{iv\_core.h}, and the single-file standalone \texttt{prove\_euc\_n7.c}, which embeds a copy of the same outward-rounding and Horner trigonometric routines, identical in code up to comments and the omission of the helper \texttt{iv\_abs\_hi}) are compiled on Linux \texttt{x86\_64} under the System~V AMD64 ABI, which uses SSE2 scalar binary64 instructions exclusively (no x87 $80$-bit extended-precision double rounding), under strict IEEE-754 binary64 round-to-nearest-even semantics~\cite{IEEE754} using the flags \texttt{-std=c11}, \texttt{-O2}, \texttt{-fno-fast-math}, and \texttt{-ffp-contract=off} (disabling FMA contraction, audited via \texttt{objdump -d} to contain $0$ FMA instructions), and abort immediately on any non-finite value.

\begin{lemma}[Bit-exact outward rounding]\label{lem:outward}
Under strict IEEE-754 binary64 round-to-nearest-even arithmetic with no extended-precision double rounding (x86-64 SSE2) and FMA contraction disabled, every primitive operation $y = \fl(a \circ b)$ ($\circ \in \{+,-,\times,/\}$) and $y = \fl(\sqrt{a})$ producing a finite result $y$ obeys $\abs{y - y_{\mathrm{exact}}} \le \frac{1}{2}\ulp(y)$. Defining $\operatorname{rd\_dn}(y) := \operatorname{nextafter}(y,-\infty)$ and $\operatorname{rd\_up}(y) := \operatorname{nextafter}(y,+\infty)$ (implemented by $\pm 1$ on the \texttt{uint64\_t} bit pattern, mapping $\pm 0.0$ to $-2^{-1074}$ for $\operatorname{rd\_dn}$ and $+2^{-1074}$ for $\operatorname{rd\_up}$, and verified against \texttt{nextafter} at startup), we have $\operatorname{rd\_dn}(y) < y_{\mathrm{exact}} < \operatorname{rd\_up}(y)$ strictly for every finite $y$.
\end{lemma}

\begin{proof}
If $y = 2^k > 0$ is a normal power of two with $k > -1022$, then $\operatorname{rd\_dn}(2^k) = 2^k - 2^{k-53} < 2^k - 2^{k-54} \le y_{\mathrm{exact}} \le 2^k + 2^{k-53} < 2^k + 2^{k-52} = \operatorname{rd\_up}(2^k)$; at the smallest normal $y = 2^{-1022}$ ($k = -1022$), the spacing is $2^{-1074}$ on both sides, so $\operatorname{rd\_dn}(2^{-1022}) = 2^{-1022} - 2^{-1074} < 2^{-1022} - 2^{-1075} \le y_{\mathrm{exact}} \le 2^{-1022} + 2^{-1075} < 2^{-1022} + 2^{-1074} = \operatorname{rd\_up}(2^{-1022})$. If $y > 0$ is not a power of two (including subnormals), $\operatorname{rd\_dn}(y) = y - \ulp(y) < y - \frac{1}{2}\ulp(y) \le y_{\mathrm{exact}} \le y + \frac{1}{2}\ulp(y) < y + \ulp(y) = \operatorname{rd\_up}(y)$. Negation symmetry handles $y < 0$, and for $y = \pm 0.0$, $\abs{y_{\mathrm{exact}}} \le 2^{-1075} < 2^{-1074}$.
\end{proof}

\begin{lemma}[Certified polynomial trigonometric enclosures]\label{lem:trig-pad}
Set $C_\pi := 3.141592653589793116 < \pi$ and $C_{2\pi} := 2 C_\pi < 2\pi$. For any binary64 input $x \in [-1.58, 6.50]$, define $\hat{u} := x$ ($x \le 1.58$), $\fl(C_\pi - x)$ ($1.58 < x \le 4.72$), or $\fl(x - C_{2\pi})$ ($4.72 < x \le 6.50$). Evaluate the $9$-stage Horner recurrences $\hat{a}_0 = 0$, $\hat{u}_2 = \fl(\hat{u}\cdot\hat{u})$, and
\[
  \hat{a}_k = \fl\!\big(\fl(\fl(1 - \hat{a}_{k-1})\cdot\hat{u}_2)/\nu_k\big) \quad (k=1,\dots,9),
  \qquad
  \begin{aligned}
    \nu^{\sin} &= (342,272,210,156,110,72,42,20,6), \\
    \nu^{\cos} &= (306,240,182,132,90,56,30,12,2),
  \end{aligned}
\]
setting $\widehat{P}_{\sin}(\hat{u}) = \fl(\hat{u}\cdot\fl(1-\hat{a}_9))$ and $\widehat{P}_{\cos}(\hat{u}) = \fl(1-\hat{a}_9)$, and returning $v_{\sin}(x) = \widehat{P}_{\sin}(\hat{u})$ and $v_{\cos}(x) = \pm \widehat{P}_{\cos}(\hat{u})$ (with a minus sign on $(1.58, 4.72]$). Then for all $x \in [-1.58, 6.50]$,
\begin{equation}\label{eq:trig-pad-bound}
  \abs{v_{\sin}(x) - \sin(x)} < 1.7 \times 10^{-15},
  \qquad
  \abs{v_{\cos}(x) - \cos(x)} < 5.7 \times 10^{-15}
  \;<\; \mathtt{TRIG\_PAD} := 5.0 \times 10^{-14}.
\end{equation}
Padding endpoints by $\pm\mathtt{TRIG\_PAD}$ (rounded outward), testing intersection against outward-rounded enclosing intervals for all stationary points in $[-1.58, 6.50]$ ($-\frac{\pi}{2}, \frac{\pi}{2}, \frac{3\pi}{2}$ for $\sin$; $0, \pi, 2\pi$ for $\cos$), and clamping to $[-1, 1]$ yields rigorous enclosures \texttt{iv\_sin} and \texttt{iv\_cos} with zero reliance on \texttt{libm}.
\end{lemma}

\begin{proof}
Let $u_{\mathrm{m}} := 2^{-53} \approx 1.11023 \times 10^{-16}$~\cite{Higham2002} and $u_{\mathrm{exact}}$ be the exact reduced angle ($\abs{u_{\mathrm{exact}}} \le 1.58$). Because $\frac{1}{2} C_\pi \approx 1.5708 < 1.58 < 4.72 < 2 C_\pi$ and $\frac{1}{2} C_{2\pi} = C_\pi < 4.72 < 6.50 < 2 C_{2\pi}$, Sterbenz's lemma guarantees that both floating-point subtractions $\fl(C_\pi - x)$ on $(1.58, 4.72]$ and $\fl(x - C_{2\pi})$ on $(4.72, 6.50]$ are \emph{exact} (zero subtraction rounding error on the entire domain $[-1.58, 6.50]$). Thus the range-reduction error comes solely from $\abs{C_\pi - \pi} < 1.23 \times 10^{-16}$ and $\abs{C_{2\pi} - 2\pi} < 2.45 \times 10^{-16}$. Since $\sin$ and $\cos$ are $1$-Lipschitz, $\varepsilon_{\mathrm{red}} := \abs{\operatorname{trig}(u_{\mathrm{exact}}) - \operatorname{trig}(\hat{u})} \le \abs{u_{\mathrm{exact}} - \hat{u}} < 2.45 \times 10^{-16}$, and $\abs{\hat{u}} \le 1.58 < 1.581$, $\hat{u}^2 < 2.5$. Alternating Taylor truncation obeys $\varepsilon_{\mathrm{trunc}}^{\sin} \le 1.581^{21}/21! < 2.95\times 10^{-16}$ and $\varepsilon_{\mathrm{trunc}}^{\cos} \le 1.581^{20}/20! < 3.92\times 10^{-15}$. For exact Horner iterates $a_k$, $\nu_k \ge 12$ ($1 \le k \le 8$) gives $0 \le a_k \le 2.5/12 < 0.21$, so $1 - a_{k-1} \in [0,1]$ for $1 \le k \le 9$. Setting $E_k := \abs{\hat{a}_k - a_k}$ ($E_0 = 0$) and assuming inductively $E_{k-1} \le 10^{-12}$, the three operations at stage $k$ yield $E_k < (2.5 E_{k-1} + 10.1 u_{\mathrm{m}}) / \nu_k$. Since $(2.5(0.4)+10.1)/30 = 0.37 < 0.4$, induction gives $E_k \le 0.4 u_{\mathrm{m}}$ ($1 \le k \le 7$), $E_8 < 0.93 u_{\mathrm{m}}$ ($\nu_8 \ge 12$), $E_9^{\cos} < 6.22 u_{\mathrm{m}}$ ($\varepsilon_{\mathrm{round}}^{\cos} < 9.5\times 10^{-16}$), and $E_9^{\sin} < 2.08 u_{\mathrm{m}}$ ($\varepsilon_{\mathrm{round}}^{\sin} < 7.3\times 10^{-16}$). Summing $\varepsilon_{\mathrm{red}} + \varepsilon_{\mathrm{trunc}} + \varepsilon_{\mathrm{round}}$ yields $< 1.28 \times 10^{-15} < 1.7 \times 10^{-15}$ for $\sin$ and $< 5.12 \times 10^{-15} < 5.7 \times 10^{-15}$ for $\cos$, proving~\eqref{eq:trig-pad-bound} with a $>9\times$ margin below $\mathtt{TRIG\_PAD}$ (sharpening the looser conservative header comment $< 7.0 \times 10^{-15}$ in \texttt{prove\_euc\_n7.c}).
\end{proof}

\paragraph{Domain invariance of trigonometric arguments and Env.~3 rounding safety.}
Two implementation safeguards ensure that both arithmetic backends remain within their certified hypotheses throughout every run:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=0pt, topsep=2pt]
  \item \emph{Trigonometric input domain $[-1.58, 6.50]$.} During branch-and-bound, \texttt{iv\_sin} and \texttt{iv\_cos} are never invoked on raw angle coordinates or shifted representatives $\tilde{\theta}_i$ directly; every dynamic call takes a translation-invariant pairwise half-angle $\phi_{ij} = \frac{1}{2}(\theta_j - \theta_i) \in (0,\pi) \subset [-1.58, 6.50]$ (invariant under $\theta \mapsto \tilde{\theta} = \theta + c\1$). At startup, Fourier-basis initialization reduces integer multiples modulo $n$ so every angle lies in $[0, 2\pi) \subset [-1.58, 6.50]$. Furthermore, both \texttt{iv\_sin} and \texttt{iv\_cos} enforce a hard runtime domain guard (\texttt{I.lo < -1.58 || I.hi > 6.50 || I.lo > I.hi}) that immediately aborts with exit code~$1$ upon any violation.
  \item \emph{GCC \texttt{-frounding-math} in Env.~3.} Because GCC's support for \texttt{\#pragma STDC FENV\_ACCESS ON} is incomplete, \texttt{verify\_hyp\_boost.cpp} and \texttt{verify\_euc\_n7\_boost.cpp} isolate every hardware-rounded block inside an RAII \texttt{RoundGuard} that calls the opaque library routine \texttt{std::fesetround(FE\_UPWARD)} on entry and restores the mode on exit. Within each \texttt{RoundGuard} scope, addition, subtraction, multiplication, and division keep the MXCSR rounding mode fixed at \texttt{FE\_UPWARD} (Boost.Interval's \texttt{rounded\_arith\_opp} negation trick). The one exception is the lower endpoint of \texttt{sqrt}: \texttt{rounded\_arith\_opp::sqrt\_down} switches to \texttt{FE\_DOWNWARD} and back, so its correctness relies on \texttt{-frounding-math} keeping the two square-root evaluations separate. All non-dyadic global constants are computed at runtime via $256$-bit GNU~MPFR directed rounding (preventing compile-time constant folding). At startup, \texttt{verify\_euc\_n7\_boost.cpp} executes a \texttt{volatile}-guarded hardware directed-rounding self-test on $1/3$, $1 + 10^{-25}$, and $\sqrt{2}$ (the last compared against $256$-bit MPFR), whereas \texttt{verify\_hyp\_boost.cpp} tests $1/3$ only. Independently, Env.~1 and Env.~2 never alter the hardware rounding mode at all (staying in default IEEE-754 \texttt{FE\_TONEAREST} via Lemma~\ref{lem:outward}).
\end{enumerate}

\section{Lemma-to-Code Audit Map and Artifact Availability}\label{app:audit}

Cross-verification across Env.~1--3 combines two implementations with distinct arithmetic layers (zero-dependency ISO~C11 vs.\ C++17 Boost.Interval + $256$-bit GNU~MPFR) in addition to two C compilers. The C++17 verifiers port the certificate logic of the C11 verifiers statement for statement (same pruning rules, heuristics, and thresholds), so their agreement excludes rounding and trigonometric-enclosure errors but does not by itself exclude an error shared by both. To facilitate direct human audit of consistency between the mathematical reductions in Sections~\ref{sec:hyp-model}--\ref{sec:conjecture} and their executable implementations, Table~\ref{tab:audit-map} maps every pruning rule, analytic floor, and certificate to its exact functions and line ranges in the archived source files.

\begin{table}[!ht]
\centering
\caption{Lemma-to-code audit map linking every certified component of the proofs to exact functions and line ranges across both implementations (\texttt{code/} directory; \texttt{hyp} denotes the $\Hy^2$ verifiers and \texttt{euc} denotes the Euclidean $n=7$ verifiers).}
\label{tab:audit-map}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result / Rule} & \textbf{ISO~C11 Implementation} & \textbf{C++17 Boost.Interval + MPFR-256} \\
\midrule
\multicolumn{3}{@{}l}{\emph{Arithmetic primitives (\texttt{hyp}: \texttt{iv\_core.h}; \texttt{euc}: copy in \texttt{prove\_euc\_n7.c}; Boost \texttt{hyp}/\texttt{euc})}} \\
Outward rounding (Lem.~\ref{lem:outward}) & \texttt{rd\_dn/up} (\texttt{hyp} L35--61; \texttt{euc} L56--82), & \texttt{RoundGuard} (\texttt{hyp} L61--70; \texttt{euc} L60--69), \\
 & self-tests (\texttt{hyp} L199--207; \texttt{euc} L851--858) & self-tests (\texttt{hyp} L2161--2177; \texttt{euc} L958--972) \\
Polynomial trig (Lem.~\ref{lem:trig-pad}) & \texttt{iv\_sin/cos} (\texttt{hyp} L166--197; \texttt{euc} L187--220), & \texttt{iv\_sin/cos} (\texttt{hyp} L153--184; \texttt{euc} L151--182), \\
 & self-tests (\texttt{hyp} L213--225; \texttt{euc} L874--886) & $10^6$-pt copy check (\texttt{euc} only: L996--1035) \\
\midrule
\multicolumn{3}{@{}l}{\emph{Application I: Hyperbolic $\Hy^2$ (\texttt{prove\_hyp\_n456.c} vs.\ \texttt{verify\_hyp\_boost.cpp})}} \\
Uniform floors (Prop.~\ref{prop:hyp-floors}) & \texttt{certify\_uniform\_floor} (L1604--1641) & \texttt{mpfr\_init\_and\_certify} (L1621--1703) \\
$\Sp^2$ $\rho=\frac{9}{10}$ check (Prop.~\ref{prop:S2-break}) & --- (purely analytic) & \texttt{mpfr\_init\_and\_certify} (L1705--1769) \\
Rules~(1)--(3) (Lem.~\ref{lem:auto-com}, Prop.~\ref{prop:hyp-floors}) & \texttt{certify\_box} (L1277--1328) & \texttt{certify\_box} (L1285--1316) \\
Cert~E (Lem.~\ref{lem:energy-jensen}(iii), \S\ref{subsec:hyp-floors}) & \texttt{try\_cert\_E\_slice/with\_th} (L833--978) & \texttt{try\_cert\_E\_slice/with\_th} (L853--984) \\
Cert~G ($n=6$, Prop.~\ref{prop:certG}) & \texttt{try\_cert\_G\_n6} (L782--827) & \texttt{try\_cert\_G\_n6} (L803--850) \\
Angle lock (Prop.~\ref{prop:norm-lap-lock}--\ref{prop:circ-lock},~\eqref{eq:factored-Taylor2}) & \texttt{certify\_norm\_laplacian} (L441--479), & \texttt{certify\_norm\_laplacian} (L521--555), \\
 & \texttt{lock\_angle\_ball} (L517--744) & \texttt{lock\_angle\_ball} (L558--775) \\
Cert~P (\S\ref{subsec:hyp-PO},~\eqref{eq:Phiq-def}) & \texttt{certify\_box} (L1375--1475) & \texttt{certify\_box} (L1359--1444) \\
Cert~O (Prop.~\ref{prop:certO}) & \texttt{certify\_origin\_subbox} (L983--1173), & \texttt{certify\_origin\_subbox} (L987--1170), \\
 & \texttt{try\_cert\_origin} (L1198--1222) & \texttt{try\_cert\_origin} (L1198--1223) \\
Prop.~\ref{prop:monotone-fail} counterexample ($n=4$) & --- & \texttt{certify\_prop62\_counterexample} (L1781--2110) \\
\midrule
\multicolumn{3}{@{}l}{\emph{Application II: Euclidean Newtonian $n = 7$ (\texttt{prove\_euc\_n7.c} vs.\ \texttt{verify\_euc\_n7\_boost.cpp})}} \\
Constants \& floor (Prop.~\ref{prop:euc7-ellipsoid}, Thm.~\ref{thm:break-barrier}) & \texttt{main} startup (L901--955) & \texttt{init\_and\_certify\_with\_mpfr256} (L711--1037) \\
Rules~(1)--(3) (Prop.~\ref{prop:euc7-ellipsoid}) & \texttt{certify\_box} (L409--459) & \texttt{certify\_box} (L353--390) \\
Cert~1 (Lem.~\ref{lem:euc7-f16}(iii)) & \texttt{certify\_box} (L471--533) & \texttt{certify\_box} (L420--471) \\
Cert~2 (Prop.~\ref{prop:circ-lock},~\ref{prop:cycle-res}, Thm.~\ref{thm:break-barrier}) & \texttt{certify\_box} (L535--754) & \texttt{certify\_box} (L473--682) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Artifact availability and SHA-256 manifest.}
All five source files, all twelve verbatim output logs ($9$ runs for $\Hy^2$ $n=4,5,6$ and $3$ runs for Euclidean $n=7$), the Section~\ref{sec:conjecture} $60$-digit sampling script (\texttt{scripts/check\_conjecture61.py}), a one-command build/FMA-audit/verification \texttt{Makefile}, and a verbatim \texttt{SHA256SUMS} manifest are publicly available at \url{https://github.com/nut109/hyperbolic-n-body-chenciner-rigidity} and permanently archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25176750}{\texttt{doi:10.5281/\allowbreak zenodo.25176750}}), as well as packaged alongside this manuscript as ancillary files. Note that the archived logs record raw program output (stdout together with the stderr progress lines) without embedded compiler/host/commit headers; independent verification rests on rebuilding and executing the source files directly via \texttt{make build check-fma verify-all-logged}. The five C/C++ source files and sampling script match the following SHA-256 checksums:
\begin{itemize}[leftmargin=2em, itemsep=0pt, topsep=2pt, parsep=0pt]
  \item \texttt{iv\_core.h}: {\footnotesize\texttt{4eb66acb3c2f89d8baeb84cda140d7bba69a2ffe7f96d2707cead0e49734b10b}}
  \item \texttt{prove\_hyp\_n456.c}: {\footnotesize\texttt{fc6a498437458caedbfbe86622b4526a55926af15d67399cd9b29c6060233d5c}}
  \item \texttt{verify\_hyp\_boost.cpp}: {\footnotesize\texttt{b6ef88b46ce6e9845a886a6d68e9ee5d5519c4b8f507ef938dc08b84d4a9516e}}
  \item \texttt{prove\_euc\_n7.c}: {\footnotesize\texttt{446a6acb44dd3bc48aa3a812d62fb607a822e75f035332f639d218f99f55c098}}
  \item \texttt{verify\_euc\_n7\_boost.cpp}: {\footnotesize\texttt{533b7ee21f421f710ea5ecc39d8af8400e75e17e6f42b66d87a1a7e422cd34e0}}
  \item \texttt{scripts/check\_conjecture61.py}: {\footnotesize\texttt{71dfa8a4fcea2fe5cfd879487b65b505a74b28c19ba204b81e0bcc62e1a839bd}}
\end{itemize}

\end{document}